\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm,top=28mm,bottom=29mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{26,64,96}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={An explicit framed integrable homotopy over SO(4) via immersion blocks and interval certification},
 pdfauthor={Nuutti Kuosa},
 pdfkeywords={Haefliger structure, framed foliation, integrable homotopy, Hurder-Vogt problem, Spin(4), Taylor model}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\SO}{\mathrm{SO}}

\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Diff}{\mathrm{Diff}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\hofib}{\operatorname{hofib}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\RP}{\mathbb{R}P}
\newcommand{\eps}{\varepsilon}

\title{\vspace{-2em}\bfseries\LARGE An explicit framed integrable homotopy over $\SO(4)$\\[3pt]
via immersion blocks and interval certification}
\author{\href{https://orcid.org/0009-0003-4770-6289}{Nuutti Kuosa}}
\date{\small 24 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $M = \SO(4)\times\R^4$, let $\mathcal{F}_0$ be the horizontal product
foliation with leaves $\SO(4)\times\{x\}$, and let $\mathcal{F}_1$ be the
twisted foliation with leaves $\{(g,gx)\mid g\in\SO(4)\}$, both equipped with
the standard constant normal framing of $\R^4$. We construct an explicit
closed-form $C^\infty$ framed codimension-$4$ foliation $\mathcal{F}$ on
$M\times[0,1]$, everywhere transverse both to the $\R^4$-fibers
$\{g\}\times\{t\}\times\R^4$ and to the slices $M\times\{t\}$, restricting
identically to $\mathcal{F}_0$ near $t=0$ and to $\mathcal{F}_1$ near $t=1$.
In codimension four, this gives an explicit geometric answer to Vogt's
Problem~F.2.2 (the case $n=4$) and answers Hurder's Problems~F.5.4 and~14.4,
using no foliation-theoretic existence theorems. The construction stacks $33$ explicit
two-chart immersion blocks over $S^3$ and $\RP^3\cong\SO(3)$ with vacuous
triple overlaps, built from universal polynomial normal fields along the Hopf
projection to monomial $2$-sphere immersions $W_n(\zeta,z)=(\zeta,z\zeta^n)$
($n=1,2,3$), a fixed-row branch-cut-free $\Spin(4)$ lift, a polynomial
homotopy $u^2\simeq\psi_{2,1}$, and an $\RP^3$-pullback cancellation, followed
by an $\SO(4)$-equivariant radial pullback to $\R^4$. The result is a computer-assisted theorem: every algebraic identity, homotopy
reduction, symmetry reduction, and chart formula (up to three small uniform
constants chosen by compactness) is proved analytically by hand, while nine
global strict inequalities on $S^3$ at exact rational tube radii
$\frac{2}{25},\frac{1}{25},\frac{1}{50}$ are rigorously certified by
outward-rounded degree-$2$ Taylor models with forward-mode automatic
differentiation, accompanied by an exported bisection-tree certificate whose
tiling and partition structure, all Stage-1 leaf midpoints, and Stage-2
anchors, poles, leaf boxes containing six numerical minimizer candidates, and
a deterministic sample of leaves are checked by an independent $55$-digit
Python verifier.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $q\ge 2$ and $M = \SO(q)\times\R^q$. Consider two smooth codimension-$q$
foliations on $M$:
\begin{itemize}
\item the horizontal product foliation $\mathcal{F}_0$ with leaves
$\mathcal{L}_0(x) = \SO(q)\times\{x\}$ ($x\in\R^q$), defined by $y=\text{const}$;
\item the twisted graph foliation $\mathcal{F}_1$ with leaves
$\mathcal{L}_1(x) = \{(g,gx)\mid g\in\SO(q)\}$ ($x\in\R^q$), defined by
$g^{-1}y=\text{const}$.
\end{itemize}
Both $\mathcal{F}_0$ and $\mathcal{F}_1$ are transverse to the $\R^q$-fibers
$\{g\}\times\R^q$ and carry the same constant vertical normal framing
$(\partial_{y_1},\dots,\partial_{y_q})$ of $T^{\mathrm{vert}}M\cong N\mathcal{F}_t$.
The diffeomorphism $(g,y)\mapsto(g,gy)$ maps $\mathcal{F}_0$ onto $\mathcal{F}_1$,
but rotates the vertical normal framing by $g$.

In the classifying theory of Haefliger structures, write $\Gamma_q^{+,\infty}$
for the \'etale groupoid of germs of orientation-preserving smooth local
diffeomorphisms of $\R^q$, let $\nu_q:B\Gamma_q^{+,\infty}\to B\SO(q)$ be the
normal bundle classifier, and let $F_q = \hofib(\nu_q)$. Near the zero section,
the twisted germ $\mathcal{F}_1$ represents the canonical frame-orbit map
$\iota_q:\SO(q)\to F_q$. Vogt asked in Rio in 1992 whether $\iota_q$ is
null-homotopic (Problem~F.2.1 in \cite{Langevin}, restated as Problem~14.3 in
\cite{Problems}), and posed the companion geometric problem
\cite[Problem~F.2.2]{Langevin}:
\begin{quote}\itshape
Give a nice geometric null-concordance of the above framed Haefliger structures
in these cases (i.e.\ for $n=3$ or $4$ -- the case $n=2$ is relatively easy).
\end{quote}
(Here $n=q$.) In the same collection, Hurder posed the global fiber-transverse problem
\cite[Problem~F.5.4]{Langevin} (with $V = M = \SO(q)\times\R^q$):
\begin{quote}\itshape
Construct a $C^2$, codimension-$q$ foliation $\mathcal{F}$ on $V\times[0,1]$
which is everywhere transverse to the fibers of
$V\times[0,1]\to\SO(q)\times[0,1]$, and restricts to $\mathcal{F}_t$ on
$V\times\{t\}$ for $t=0,1$. The existence of such a foliation is known
(abstractly) for $q\le 4$. Even in low dimensions it is an open problem to
produce the concordance $\mathcal{F}$ by an explicit process.
\end{quote}
In Hurder's 2003 problem set \cite[Problem~14.4]{Problems}, this reads:
\begin{quote}\itshape
Construct an explicit framed integrable homotopy from $\mathcal{F}_1$ to
$\mathcal{F}_0$. That is, give a $C^2$, codimension-$q$ framed foliation
$\mathcal{F}$ on $M\times[0,1]$ which is everywhere transverse to the slices
of $M\times\{t\}$, and restricts to $\mathcal{F}_t$ on $M\times\{t\}$ for
$t=0,1$. The existence of such a foliation is known (abstractly) for $q\le 4$.
\end{quote}

Abstract existence of a framed null-concordance is classical for $q=3$ (from
Haefliger's $q$-connectivity \cite{Haefliger} and the $(q+1)$-connectivity of
Mather and Thurston; see \cite{Thurston} and \cite[Theorem~3.3]{Flat}) and is known abstractly for $q=4$ (as
noted in \cite[Problem~F.5.4]{Langevin}, \cite[Problem~14.4]{Problems}, and
\cite[Question~9.2]{NY}) and $q=5$ \cite{KuosaQ5} (with a general connectivity
criterion in \cite{KuosaCrit}). A December 2026 manuscript \cite{Smooth} and
its companion note \cite{Frame} treat the smooth Haefliger--Thurston conjecture
abstractly. Those homotopy-theoretic arguments establish existence rather than
exhibiting explicit charts, transition germs, or an integrable homotopy on
$M\times[0,1]$.

The purpose of the present paper is to give a complete, self-contained,
closed-form $C^\infty$ construction in codimension $q=4$ (explicit up to small
uniform geometric constants $\delta,\eta,\eps_{\mathrm{fib}}>0$; see
Remark~\ref{rem:eps-existential}) via an immersion-block calculus, using no
foliation-theoretic existence theorems (neither Haefliger, Thurston, Phillips,
nor Smale--Hirsch). Our main result is a \emph{computer-assisted theorem}:
every geometric, algebraic, and topological step is proved analytically by
hand, modulo nine global strict inequalities on $S^3$ that are rigorously
certified by interval arithmetic.

\begin{theorem}\label{thm:main}
Let $M = \SO(4)\times\R^4$, and let $\mathcal{F}_0$ and $\mathcal{F}_1$ be the
horizontal and twisted codimension-$4$ foliations on $M$ equipped with the
standard constant vertical framing of $\R^4$.
\begin{enumerate}
\item There exist uniform positive constants $(\delta,\eta,\eps_{\mathrm{fib}})$
(chosen by compactness; see Remark~\ref{rem:eps-existential}) and an explicit
closed-form $C^\infty$ framed codimension-$4$ foliation $\mathcal{F}_{\mathrm{ball}}$
on $\SO(4)\times[0,1]\times B_{\eps_{\mathrm{fib}}}^4(0)$, built as a stack of
$33$ two-chart immersion blocks with vacuous triple overlaps (whose transition
germs use local inverse branches of the collar immersions), whose submersion
charts satisfy $D_y F_\alpha\in\GL_4^+(\R)$ everywhere and which restricts
identically to $\mathcal{F}_0$ near $t=0$ and to $\mathcal{F}_1$ near $t=1$.
\item Pulling $\mathcal{F}_{\mathrm{ball}}$ back by the $\SO(4)$-equivariant
radial diffeomorphism $\widetilde{\rho}_{\eps_{\mathrm{fib}}}:\R^4\to B_{\eps_{\mathrm{fib}}}^4(0)$
given by $\widetilde{\rho}_\eps(x) := x/\sqrt{1+|x|^2/\eps^2}$ yields an
explicit closed-form $C^\infty$ framed codimension-$4$ foliation $\mathcal{F}$ on
$M\times[0,1]$ which is everywhere transverse to every $\R^4$-fiber
$\{g\}\times\{t\}\times\R^4$ and hence to every slice $M\times\{t\}$, carries
the standard vertical normal framing globally, and restricts identically to
$\mathcal{F}_0$ near $t=0$ and to $\mathcal{F}_1$ near $t=1$.
\end{enumerate}
Replacing $t$ by $1-t$ yields the framed integrable homotopy from
$\mathcal{F}_1$ to $\mathcal{F}_0$. In particular, in codimension four, Theorem~\ref{thm:main}
gives an explicit geometric form of the answer to \cite[Problem~F.2.2]{Langevin}
(the case $n=4$) and answers \cite[Problem~F.5.4]{Langevin} and
\cite[Problem~14.4]{Problems}.
\end{theorem}

\paragraph{Structure of the proof: analytic core versus certified inequalities.}
We draw a sharp boundary between what is proved by hand and what is certified
by computer:
\begin{itemize}
\item \textbf{Proved analytically by hand (\S\S2--8 and \S9.1):}
the radial pullback (Lemma~\ref{lem:radial}) and Ehresmann incompleteness
(Proposition~\ref{prop:ehresmann}); the Two-Chart Immersion Block Lemma
(Lemma~\ref{lem:block}) and block-stacking calculus (Lemma~\ref{lem:calculus});
the universal polynomial normal fields $n_n(z_1,z_2)$ along the Hopf map to
$W_n(\zeta,z)=(\zeta,z\zeta^n)$, their exact orthogonality, $\Z_{2n}$-symmetry,
and sharp global minima $\min_{S^3}|n_1|=\sqrt{7}/4$, $\min_{S^3}|n_2|=1/2$,
$\min_{S^3}|n_3|=1/4$ (Theorem~\ref{thm:universal-nn}); the Gauss normal
identity, right-$S^1$ equivariance, and left-$\Z_{2n}$ invariance
(Proposition~\ref{prop:symmetries}); the fixed-row $\Spin(4)$ extraction
identity and the degree deduction $[D\phi_{g_n}]=(-4,1),(-9,0),(-16,-3)$ from
the nine inequalities (Proposition~\ref{prop:spin-lift}); the keystone
polynomial homotopy $P_t:u^2\simeq\psi_{2,1}$ and the algebraic $\psi$-bridge
(Section~\ref{sec:keystone}); the $16$-block chain on $S^3$
(Theorem~\ref{thm:S3-chain}); the $\RP^3$-pullback cancellation and $33$-block
assembly on $\SO(4)\cong S^3\times\SO(3)$ (as manifolds, via $g=L_u\circ h$;
Theorem~\ref{thm:SO4-chain}); and the
rational Hopf fundamental-domain covering of $S^3$ (Lemma~\ref{lem:covering}).
\item \textbf{Certified by interval arithmetic (\S9.2--\S9.3, Theorem~\ref{thm:cert}):}
for $n=1,2,3$ at the three exact rational tube radii
$\eps_{\mathrm{tube}} = \frac{2}{25}, \frac{1}{25}, \frac{1}{50}$, the nine
strict inequalities on all of $S^3$:
\[
 D_n(u) > 0, \qquad f_1^{(n)}(u) > 0, \qquad f_2^{(n)}(u) > -1.
\]
These are established globally on $S^3$ by an outward-rounded degree-$2$
Taylor-model and forward-mode automatic-differentiation computation using only
the elementary operations $+,-,\times,\div,\sqrt{\cdot}$ in IEEE-754 binary64
with zero transcendental functions, zero finite differences, and exact
arbitrary-precision integer dyadic volume accounting, accompanied by an
exported bisection-tree certificate and an independent pure-Python
$55$-digit decimal verifier.
\end{itemize}
We also note (Remark~\ref{rem:eps-existential}) that the small uniform
constants $(\delta,\eta,\eps_{\mathrm{fib}})$ in Lemma~\ref{lem:block} and
Theorem~\ref{thm:main}(1) are existential (obtained by compactness from
curvature bounds for $\delta$, collar bounds for $\eta$, and openness of
$\GL_4^+(\R)$ for $\eps_{\mathrm{fib}}$), which suffices without loss for the global $\R^4$
statement in Theorem~\ref{thm:main}(2). As in Proposition~\ref{prop:ehresmann},
any global foliation $\mathcal{F}$ satisfying Theorem~\ref{thm:main}(2) is
necessarily \emph{not} Ehresmann-complete; Hurder's Problems~F.5.4 and~14.4
impose transversality rather than Ehresmann completeness, and as shown in
Remark~\ref{rem:affine}, genuine nonlinear transition germs remain unavoidable.

\paragraph{Relation to codimensions three and five.}
The immersion-block mechanism of this paper is specific to codimension four
because the base $3$-manifolds $S^3$ and $\RP^3$ have codimension one in
$\R^4$, allowing tubular collars of immersions $S^3,\RP^3\looparrowright\R^4$
to serve directly as concordance blocks. In codimension $q=3$, no closed
$3$-manifold immerses in $\R^3$, so a genuinely different construction
(turning the projective Hopf line field on $\SO(3)\times\R$ and folding by inversion) is
required; this is constructed using purely analytic estimates (without
numerical certification) in \cite{KuosaQ3}. In
codimension $q=5$, abstract null-homotopy of the frame orbit $\iota_5$ was
proved in \cite[Theorem~1.1 and Lemma~6.1]{KuosaQ5} (which notes explicitly
that it supplies neither an equivariant contraction nor an explicit integrable
homotopy as sought in Problem~14.4); constructing an explicit codimension-$5$
integrable homotopy remains open. The present proof is completely
self-contained and independent of \cite{Smooth,Frame}.

\section{Preliminaries, conventions, and \texorpdfstring{$\Spin(4)$}{Spin(4)} algebra}\label{sec:prelim}

\subsection{Framed Haefliger structures, radial extension, and Ehresmann incompleteness}

A smooth transversely oriented codimension-$4$ \emph{Haefliger structure}
($\Gamma_4^+$-structure) on a manifold $X$ consists of an open cover
$\{U_\alpha\}$ of $X$, smooth maps $F_\alpha:U_\alpha\to\R^4$, and smooth
transition germs $\gamma_{\beta\alpha}:U_\alpha\cap U_\beta\to\Gamma_4^{+,\infty}$
satisfying $F_\beta = \gamma_{\beta\alpha}(p)\circ F_\alpha$ near every
$p\in U_\alpha\cap U_\beta$ and
$\gamma_{\gamma\beta}(p)\circ\gamma_{\beta\alpha}(p)=\gamma_{\gamma\alpha}(p)$
on every triple overlap. When every $F_\alpha$ is a submersion, the kernel
distribution $\ker DF_\alpha$ defines a smooth codimension-$4$ foliation
$\mathcal{F}$ on $X$.

Let $X = M_0\times[0,1]\times U$, where $M_0$ is a smooth manifold and
$U\subset\R^4$ is either $B_\eps^4(0)$ or $\R^4$ with fiber coordinate
$y\in U$. If every chart $F_\alpha(h,t,y)$ satisfies
$D_y F_\alpha(h,t,y)\in\GL_4^+(\R)$ everywhere on $U_\alpha$, then:
(1) each $F_\alpha$ is a submersion whose kernel $T\mathcal{F}$ is transverse
to the vertical bundle $T^{\mathrm{vert}}X = \{0\}\times\{0\}\times\R^4$, so
$\mathcal{F}$ is everywhere transverse to every fiber $\{h\}\times\{t\}\times U$
and a fortiori to every slice $M_0\times\{t\}\times U$; and
(2) $T^{\mathrm{vert}}X$ projects isomorphically onto $N\mathcal{F}=TX/T\mathcal{F}$,
endowing $N\mathcal{F}$ with the constant global vertical framing
$(\partial_{y_1},\dots,\partial_{y_4})$ matching the standard framing at
$t=0$ and $t=1$.

\begin{lemma}[Radial pullback in dimension four]\label{lem:radial}
For any $\eps>0$, the map
\[
 \widetilde{\rho}_\eps:\R^4\longrightarrow B_\eps^4(0),
 \qquad
 \widetilde{\rho}_\eps(x) := \frac{x}{\sqrt{1+|x|^2/\eps^2}},
\]
is an $\SO(4)$-equivariant orientation-preserving $C^\infty$ diffeomorphism
with inverse $\widetilde{\rho}_\eps^{-1}(y) = y/\sqrt{1-|y|^2/\eps^2}$ and
Jacobian determinant $\det D\widetilde{\rho}_\eps(x) = (1+|x|^2/\eps^2)^{-3}>0$.
Pulling back a fiber-transverse framed foliation on
$\SO(4)\times[0,1]\times B_\eps^4(0)$ via $(g,t,x)\mapsto(g,t,\widetilde{\rho}_\eps(x))$
preserves fiber-transversality and both endpoint foliations $\mathcal{F}_0$
and $\mathcal{F}_1$, and the pulled-back foliation carries the standard
vertical normal framing of the source.
\end{lemma}

\begin{proof}
Direct differentiation gives
$D\widetilde{\rho}_\eps(x) = (1+|x|^2/\eps^2)^{-1/2}\bigl(I_4 - \frac{xx^\top}{\eps^2+|x|^2}\bigr)$,
whose eigenvalues are $(1+|x|^2/\eps^2)^{-3/2}$ on $\R x$ and
$(1+|x|^2/\eps^2)^{-1/2}$ with multiplicity $3$ on $x^\perp$, giving
$\det D\widetilde{\rho}_\eps(x) = (1+|x|^2/\eps^2)^{-3}>0$. For every chart
$F_\alpha$ with $D_y F_\alpha\in\GL_4^+(\R)$, the pullback
$\widetilde{F}_\alpha(g,t,x) := F_\alpha(g,t,\widetilde{\rho}_\eps(x))$ has
$D_x\widetilde{F}_\alpha = (D_y F_\alpha)\,D\widetilde{\rho}_\eps\in\GL_4^+(\R)$.
At $t=0$ the leaves $\widetilde{\rho}_\eps(x)=\text{const}$ are $x=\text{const}$
($\mathcal{F}_0$), and at $t=1$ the $\SO(4)$-equivariance
$g^{-1}\widetilde{\rho}_\eps(x) = \widetilde{\rho}_\eps(g^{-1}x)$ implies that
the leaves $g^{-1}\widetilde{\rho}_\eps(x)=\text{const}$ are $g^{-1}x=\text{const}$
($\mathcal{F}_1$).
Equip the pulled-back foliation with the normal framing obtained by projecting
the standard vertical coordinate fields $(\partial_{x_1},\dots,\partial_{x_4})$
of the source to the normal quotient. In source vertical coordinates, the
literal differential pullback of the target vertical frame is
$D\widetilde{\rho}_\eps(x)^{-1}e_i$; since $D\widetilde{\rho}_\eps(x)$ is
symmetric positive definite with $D\widetilde{\rho}_\eps(0)=I_4$, these two
frames agree identically along the zero section $x=0$ and are canonically
homotopic through positive definite changes of frame
$(1-s)I_4 + s\,D\widetilde{\rho}_\eps(x)^{-1}$. The source vertical framing
restricts identically to the prescribed standard framing on both ends.
\end{proof}

A smooth foliation $\mathcal{F}$ on $\SO(q)\times[0,1]\times\R^q$ transverse
to the fibers of $\pi:\SO(q)\times[0,1]\times\R^q\to\SO(q)\times[0,1]$ defines
a flat Ehresmann connection on $\pi$; it is called \emph{Ehresmann-complete} if
every smooth path in $\SO(q)\times[0,1]$ admits a unique smooth horizontal
lift in a leaf of $\mathcal{F}$ from every starting point in its initial fiber.

\begin{proposition}[Impossibility of Ehresmann completeness]\label{prop:ehresmann}
For every $q\ge 2$, no Ehresmann-complete smooth foliation concordance
$\mathcal{F}$ on $\SO(q)\times[0,1]\times\R^q$, transverse to the $\R^q$-fibers,
can restrict to $\mathcal{F}_0$ at $t=0$ and $\mathcal{F}_1$ at $t=1$.
\end{proposition}

\begin{proof}
Suppose $\mathcal{F}$ were Ehresmann-complete. Because $\SO(q)\times[0,1]$
deformation retracts onto $\SO(q)\times\{0\}$ where $\mathcal{F}|_{t=0}=\mathcal{F}_0$
is the product foliation with trivial holonomy, the flat Ehresmann connection
has trivial global holonomy. Hence horizontal transport from $(I_q,0)$ to
$(g,t)$ is path-independent and defines a smooth map $(g,t,c)\mapsto\Phi_{g,t}(c)$
with $\Phi_{g,t}\in\Diff^+(\R^q)$ and $\Phi_{g,0}=\id_{\R^q}$, continuous in
$C^1_{\mathrm{loc}}$. For each $c\in\R^q$, the leaf through $(I_q,0,c)$ is the
graph $\{(g,t,\Phi_{g,t}(c))\}$, whose restriction to $t=1$ lies in a single
leaf $\{(g,g c')\}$ of $\mathcal{F}_1$. Evaluating at $g=I_q$ gives
$c' = \Phi_{I_q,1}(c)$, so $\Phi_{g,1} = g\circ\psi$ for the fixed
diffeomorphism $\psi := \Phi_{I_q,1}\in\Diff^+(\R^q)$. Putting
$\Psi_{g,t}(x) := \Phi_{g,t}(\psi^{-1}(x)) - \Phi_{g,t}(\psi^{-1}(0))$, we
have $\Psi_{g,t}(0)=0$, $\Psi_{g,0}(x)=\psi^{-1}(x)-\psi^{-1}(0)$ independent
of $g$, and $\Psi_{g,1}(x) = gx$. Differentiating at $x=0$ yields a continuous
homotopy $(g,t)\mapsto D\Psi_{g,t}(0)\in\GL_q^+(\R)\simeq\SO(q)$ from the
constant map $D(\psi^{-1})(0)$ to $g\mapsto g$, contradicting the
non-contractibility of $\SO(q)$ for $q\ge 2$.
\end{proof}

\begin{remark}[Unavoidability of nonlinear transition germs]\label{rem:affine}
Even without Ehresmann completeness, no smooth foliation concordance
$\mathcal{F}$ on $\SO(4)\times[0,1]\times B_\eps^4(0)$ with
$D_y F_\alpha\in\GL_4^+(\R)$ everywhere, restricting to $\mathcal{F}_0$ near
$t=0$ and $\mathcal{F}_1$ near $t=1$, can be defined by an atlas whose
transition germs are all affine (locally constant in $\mathrm{Aff}^+(\R^4)$).
Indeed, pulling back to the universal cover
$\widetilde{X} = \Spin(4)\times[0,1]\times B_\eps^4(0)$ and developing the
locally constant affine cocycle produces a global smooth submersion
$\widetilde{D}:\widetilde{X}\to\R^4$ with $D_y\widetilde{D}\in\GL_4^+(\R)$
and an affine monodromy $T\in\mathrm{Aff}^+(\R^4)$ for the nontrivial deck
transformation $\tau(\tilde{g},t,y)=(-\tilde{g},t,y)$. On a collar
$t\le\delta_0$ where $\mathcal{F}=\mathcal{F}_0$, the lifted leaves
$\Spin(4)\times[0,\delta_0]\times\{y\}$ are connected, so
$\widetilde{D}(\tilde{g},t,y) = f_0(y)$ for a local diffeomorphism
$f_0:B_\eps^4(0)\to\R^4$.
Since $\tau$ fixes $y$, $T\circ f_0 = f_0$ on an open set, forcing $T=\id$.
Hence $\widetilde{D}$ descends to a global submersion
$D:\SO(4)\times[0,1]\times B_\eps^4(0)\to\R^4$. Near $t=1$, $D$ is constant on
the connected leaves $\{(g,t,gx)\}$ of $\mathcal{F}_1$, so
$D(g,1,y) = f_1(g^{-1}y)$ for a local diffeomorphism $f_1:B_\eps^4(0)\to\R^4$. Then
$(g,t)\mapsto D_y D(g,t,0)\in\GL_4^+(\R)$ is a homotopy from the constant map
$Df_0(0)$ to $g\mapsto Df_1(0)g^{-1}$, contradicting the non-triviality of
$g\mapsto g^{-1}$ in $[\SO(4),\GL_4^+(\R)]$ (inversion induces $-\id$ on
$\pi_3(\SO(4))\cong\Z^2$). Since the radial diffeomorphism
$\widetilde{\rho}_\eps$ of Lemma~\ref{lem:radial} preserves transition germs,
the same obstruction applies equally to the global foliation $\mathcal{F}$ of
Theorem~\ref{thm:main}(2).
\end{remark}

\subsection{Quaternions, Hopf map, and \texorpdfstring{$\Spin(4)$}{Spin(4)} conventions}

Identify $\R^4\cong\C^2\cong\HH$ via
\[
 u = (x_0,x_1,x_2,x_3) \longleftrightarrow (z_1,z_2) = (x_0+ix_1,\; x_2+ix_3)
 \longleftrightarrow z_1 + z_2 j = x_0 + x_1 i + x_2 j + x_3 k,
\]
with standard Hamilton rules $i^2=j^2=k^2=ijk=-1$ and standard basis
$(e_0,e_1,e_2,e_3)=(1,i,j,k)$. Note that $j z = \bar{z} j$ for $z\in\C$, and
the conjugate is $\bar{u} = \bar{z}_1 - z_2 j$. Equip $S^3\subset\R^4$ with
the outward-normal-first boundary orientation from $D^4$: at every $u\in S^3$,
the left-invariant frame $(ui,uj,uk)$ is a positively oriented orthonormal
basis of $T_u S^3$, satisfying $\det[u,\,ui,\,uj,\,uk] = +1$.

The Hopf projection $p:S^3\to S^2 = \{(\zeta,z)\in\C\times\R : |\zeta|^2+z^2=1\}$
is defined by
\begin{equation}\label{eq:hopf}
 p(z_1,z_2) := \bigl(2z_1\bar{z}_2,\; |z_1|^2 - |z_2|^2\bigr) = (\zeta,z).
\end{equation}
Denote left and right quaternion multiplications by $L_q(v) := qv$ and
$R_q(v) := vq$. Define the universal double cover
$\Phi:S^3_L\times S^3_R\xrightarrow{2:1}\SO(4)$ by
\begin{equation}\label{eq:Phi}
 \Phi(q_1,q_2)(v) := q_1\,v\,\bar{q}_2 = (L_{q_1}\circ R_{q_2}^{-1})(v)
 \qquad (v\in\HH\cong\R^4).
\end{equation}
Then $\Phi(p_1,p_2)\circ\Phi(q_1,q_2) = \Phi(p_1 q_1, p_2 q_2)$ and
$\Phi(q_1,q_2)^{-1} = \Phi(\bar{q}_1,\bar{q}_2)$, with kernel
$\ker\Phi = \{(1,1),(-1,-1)\}$. The subgroup
$\SO(3) := \{h\in\SO(4) : h(1)=1\}$ consists of the conjugations
$\Ad_q := \Phi(q,q)$ ($q\in S^3$), identifying $\SO(3)\cong\RP^3 = S^3/\{\pm 1\}$.
Every $g\in\SO(4)$ decomposes uniquely as
\begin{equation}\label{eq:SO4-decomp}
 g = L_u\circ h, \qquad u := g(1)\in S^3, \quad h := L_u^{-1}\circ g\in\SO(3).
\end{equation}

For maps $q:S^3\to S^3$, write $\deg(q)\in\Z$ for the topological degree
(with $\deg(u\mapsto u)=+1$ and $\deg(u\mapsto\bar{u})=-1$). Under the
isomorphism $\Phi_*:\pi_3(S^3_L)\oplus\pi_3(S^3_R)\xrightarrow{\sim}\pi_3(\SO(4))\cong\Z^2$,
the homotopy class of $M(u) = \Phi(q_1(u),q_2(u))$ is
$[M] = (\deg q_1,\deg q_2)$. In particular,
\[
 [L_u]=(+1,0),\qquad [R_u^{-1}]=(0,+1),\qquad [\Ad_u]=(+1,+1),\qquad
 [-\Phi(\bar{u},u)]=(-1,+1).
\]

\begin{lemma}[Rank-$1$ $\Spin(4)$ extraction identity]\label{lem:spin-extract}
For any $M = \Phi(q_1,q_2)\in\SO(4)$ ($q_1,q_2\in S^3$), define the $4\times 4$
matrix $Q(M)$ by
\begin{equation}\label{eq:spinQ}
 Q_{ab}(M) := \frac{1}{4}\sum_{c=0}^3 \bigl\langle M(e_c),\; e_a e_c \bar{e}_b\bigr\rangle
 \qquad (a,b\in\{0,1,2,3\}).
\end{equation}
Then $Q_{ab}(M) = (q_1)_a\,(q_2)_b$ identically. In particular, $Q(M)$ is a
rank-$1$ matrix of Frobenius norm $1$ whose row $a$ equals $(q_1)_a\,q_2^\top$.
\end{lemma}

\begin{proof}
Since $M(e_c) = q_1 e_c \bar{q}_2$ and multiplication by unit quaternions is
orthogonal, $\langle q_1 e_c \bar{q}_2,\, e_a e_c \bar{e}_b\rangle =
\langle (\bar{e}_a q_1) e_c,\, e_c (\bar{e}_b q_2)\rangle$. Expanding
$A := \bar{e}_a q_1 = \sum_r A_r e_r$ and $B := \bar{e}_b q_2 = \sum_s B_s e_s$,
for each pair $(r,s)$ we have
$\sum_{c=0}^3 \langle e_r e_c,\, e_c e_s\rangle = \sum_{c=0}^3 \mathrm{Re}(\bar{e}_c \bar{e}_r e_c e_s)$.
Now $\sum_{c=0}^3 \bar{e}_c \bar{e}_r e_c$ equals $4$ if $r=0$ and $0$ if
$r\in\{1,2,3\}$ (for $r=1$: $(-i)+(-i)+i+i = 0$ for $c=0,1,2,3$, and similarly
for $r=2,3$). Thus $\sum_{c=0}^3 \langle A e_c, e_c B\rangle = 4 A_0 B_0$. Finally,
$A_0 = \mathrm{Re}(\bar{e}_a q_1) = (q_1)_a$ and
$B_0 = \mathrm{Re}(\bar{e}_b q_2) = (q_2)_b$, proving \eqref{eq:spinQ}.
\end{proof}

\section{The two-chart immersion-block calculus}\label{sec:blocks}

Let $\beta:\R\to[0,1]$ be the standard $C^\infty$ flat-ended step function
\[
 \beta(x) := \begin{cases}
  0, & x\le 0, \\
  \dfrac{e^{-1/x}}{e^{-1/x}+e^{-1/(1-x)}}, & 0<x<1, \\
  1, & x\ge 1.
 \end{cases}
\]
Whenever we concatenate a finite sequence of smooth homotopies
$\Lambda_1,\dots,\Lambda_r:M\times[0,1]\to\GL_4^+(\R)$ with matching endpoints
$\Lambda_k(\cdot,1)=\Lambda_{k+1}(\cdot,0)$, we reparametrize each stage by
$s\mapsto\beta(r s - (k-1))$ on $[\frac{k-1}{r},\frac{k}{r}]$; because all
derivatives of $\beta$ vanish at $0$ and $1$, the resulting concatenated
homotopy is $C^\infty$ on $M\times[0,1]$.

\begin{lemma}[Two-chart framed immersion block]\label{lem:block}
Let $M$ be a closed oriented smooth $3$-manifold equipped with a smooth
Riemannian metric, let $V = M\times(-\delta,\delta)$ be oriented by
$(\partial_s,\text{base orientation})$, and let
$\psi_0,\psi_1:V\looparrowright\R^4$ be two orientation-preserving smooth
immersions with transition Jacobian
\[
 \Gamma(h) := D\psi_1(h,0)\,D\psi_0(h,0)^{-1} \in \GL_4^+(\R)
 \qquad (h\in M).
\]
Let $B:M\to\SO(4)$ be a smooth map joined to $\Gamma$ by a smooth homotopy
$\Lambda:M\times[0,1]\to\GL_4^+(\R)$ with $\Lambda(h,0)=\Gamma(h)$ and
$\Lambda(h,1)=B(h)$. Fix $\eta>0$ small enough that the map
\[
 \iota(h,y) := \mathrm{Exp}_{(h,0)}\bigl(\eta\,D\psi_0(h,0)^{-1}y\bigr)\in V
\]
(using the product Riemannian exponential on $V = M\times(-\delta,\delta)$) is
well defined and smooth on $M\times B_1^4(0)$. Cover $[0,1]$ by the two
relatively open intervals $U_0 := [0,\frac{2}{3})$ and
$U_1 := (\frac{1}{3},1]$, and define smooth maps
$F_\alpha:M\times U_\alpha\times B_1^4(0)\to\R^4$ ($\alpha=0,1$) by
\begin{align}
 F_0(h,t,y) &:= \bigl(1-\beta(6t-1)\bigr)y
  + \beta(6t-1)\,\frac{1}{\eta}\,\psi_0\bigl(\iota(h,y)\bigr), \label{eq:F0}\\
 F_1(h,t,y) &:= \bigl(1-\beta(6t-4)\bigr)\,\frac{1}{\eta}\,\psi_1\bigl(\iota(h,y)\bigr)
  + \beta(6t-4)\,\Lambda\bigl(h,\,\beta(12t-10)\bigr)\,y. \label{eq:F1}
\end{align}
Then there exists a uniform radius $\eps_0\in(0,1)$ such that the two-chart
atlas $(F_0,F_1)$ defines a smooth framed codimension-$4$ foliation on
$M\times[0,1]\times B_{\eps_0}^4(0)$ satisfying:
\begin{enumerate}
\item $F_0(h,t,y) = y$ identically on $t\in[0,\frac{1}{6}]$, and
$F_1(h,t,y) = B(h)y$ identically on $t\in[\frac{11}{12},1]$;
\item $D_y F_\alpha(h,t,y)\in\GL_4^+(\R)$ everywhere on
$M\times U_\alpha\times B_{\eps_0}^4(0)$;
\item on the entire overlap $U_0\cap U_1 = (\frac{1}{3},\frac{2}{3})$,
$F_0(h,t,y) = \frac{1}{\eta}\psi_0(\iota(h,y))$ and
$F_1(h,t,y) = \frac{1}{\eta}\psi_1(\iota(h,y))$; consequently, near each
point $p=(h_0,t_0,y_0)\in M\times(\frac{1}{3},\frac{2}{3})\times B_{\eps_0}^4(0)$,
we have $F_1 = \gamma_{10}(p)\circ F_0$ with the orientation-preserving
transition germ
\[
 \gamma_{10}(p) := \operatorname{germ}_{F_0(p)}\!\left(z\longmapsto
 \frac{1}{\eta}\,\psi_1\bigl(\psi_{0,p}^{-1}(\eta z)\bigr)\right)
 \in \Gamma_4^{+,\infty},
\]
which is independent of $t$ and given near every point by the same formula,
with the local inverse branch $\psi_{0,p}^{-1}$ of the immersion $\psi_0$
uniquely determined by $\iota(h_0,y_0)$. Triple overlaps are vacuous.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $D\mathrm{Exp}_{(h,0)}(0) = \id$, the chain rule at $y=0$ gives
\begin{align*}
 D_y\Bigl(\frac{1}{\eta}\psi_0\circ\iota\Bigr)\Big|_{y=0}
 &= D\psi_0(h,0)\,D\psi_0(h,0)^{-1} = I_4, \\
 D_y\Bigl(\frac{1}{\eta}\psi_1\circ\iota\Bigr)\Big|_{y=0}
 &= D\psi_1(h,0)\,D\psi_0(h,0)^{-1} = \Gamma(h).
\end{align*}
Evaluate $D_y F_\alpha(h,t,0)$ across both charts:
\begin{itemize}
\item On $U_0 = [0,\frac{2}{3})$,
$D_y F_0(h,t,0) = (1-\beta(6t-1))I_4 + \beta(6t-1)I_4 = I_4\in\GL_4^+(\R)$.
\item On $(\frac{1}{3},\frac{5}{6}]\subset U_1$, we have $12t-10\le 0$, so
$\beta(12t-10)\equiv 0$ and $\Lambda(h,0)=\Gamma(h)$, giving
$D_y F_1(h,t,0) = (1-\beta(6t-4))\Gamma(h) + \beta(6t-4)\Gamma(h) = \Gamma(h)\in\GL_4^+(\R)$.
\item On $[\frac{5}{6},1]\subset U_1$, we have $6t-4\ge 1$, so
$\beta(6t-4)\equiv 1$ and $F_1(h,t,y) = \Lambda(h,\beta(12t-10))y$, hence
$D_y F_1(h,t,y) = \Lambda(h,\beta(12t-10))\in\GL_4^+(\R)$ for all $y$.
\end{itemize}
Because $M\times[0,\frac{2}{3}]$ and $M\times[\frac{1}{3},1]$ are compact and
$\GL_4^+(\R)$ is open in $\R^{4\times 4}$, there exists a uniform
$\eps_0\in(0,1)$ such that $D_y F_\alpha(h,t,y)\in\GL_4^+(\R)$ everywhere on
$M\times U_\alpha\times B_{\eps_0}^4(0)$, proving (2). Property~(1) holds
because $6t-1\le 0$ for $t\le\frac{1}{6}$ (so $\beta(6t-1)=0$) and
$6t-4\ge 1$, $12t-10\ge 1$ for $t\ge\frac{11}{12}$ (so $\beta(6t-4)=\beta(12t-10)=1$
and $\Lambda(h,1)=B(h)$).

For (3), on $U_0\cap U_1 = (\frac{1}{3},\frac{2}{3})$ we have $6t-1\ge 1$ and
$6t-4\le 0$, so $F_0(h,t,y) = \frac{1}{\eta}\psi_0(\iota(h,y))$ and
$F_1(h,t,y) = \frac{1}{\eta}\psi_1(\iota(h,y))$. Near any
$p=(h_0,t_0,y_0)$ with $t_0\in(\frac{1}{3},\frac{2}{3})$, the immersion
$\psi_0$ restricts to a diffeomorphism $\psi_{0,p}$ from an open neighborhood
$W_p\subset V$ of $\iota(h_0,y_0)$ onto an open neighborhood of
$\psi_0(\iota(h_0,y_0)) = \eta F_0(p)$. For $(h,t,y)$ near $p$ with
$\iota(h,y)\in W_p$, we have $\iota(h,y) = \psi_{0,p}^{-1}(\eta F_0(h,t,y))$
and hence $F_1(h,t,y) = \frac{1}{\eta}\psi_1(\psi_{0,p}^{-1}(\eta F_0(h,t,y)))$.
Its Jacobian determinant is
$\det(D\psi_1(\iota(h_0,y_0))\,D\psi_0(\iota(h_0,y_0))^{-1})>0$ because both
$\psi_0$ and $\psi_1$ are orientation-preserving immersions. Since the cover
has only two open sets, triple overlaps are vacuous.
\end{proof}

\begin{remark}[On the existential constants $\delta,\eta,\eps_{\mathrm{fib}}$ and closed-form exponentials]\label{rem:eps-existential}
In every application of Lemma~\ref{lem:block} below, $M$ is either $S^3$ or $\RP^3$ with the standard
round metric of constant curvature $+1$, whose Riemannian exponential on
$V = M\times(-\delta,\delta)$ is completely elementary:
$\mathrm{Exp}_{(u,0)}(v,s) = (\cos|v|\,u + \frac{\sin|v|}{|v|}v,\, s)$ for
$v\in T_u S^3$. Every chart formula in Theorem~\ref{thm:main} is closed-form
up to three small uniform positive constants chosen by compactness: the normal
collar half-width $\delta>0$ in Lemma~\ref{lem:calculus}(4) (below the inverse
maximum principal curvature of $g_n$), the exponential step $\eta>0$ in
Lemma~\ref{lem:block} (keeping the $s$-coordinate of $\iota(h,y)$ inside
$(-\delta,\delta)$, e.g.\ $\eta<\delta$ when $\psi_0=\psi_{\mathrm{std}}$ and
$\eta<\delta/\max\|\widetilde{B}_{g_1}^{-1}\|_{\mathrm{op}}$ when
$\psi_0=\psi_{g_1}$ or $\psi_{\bar{g}_1}$), and the fiber ball radius $\eps_{\mathrm{fib}} = \min_k\eps_k > 0$.
All three are in principle computable from explicit $C^2$ bounds on the
immersions $g_n$ and homotopies, and leaving $\eps_{\mathrm{fib}}>0$
existential incurs no loss in Theorem~\ref{thm:main}(2) because
Lemma~\ref{lem:radial} rescales any $B_{\eps_{\mathrm{fib}}}^4(0)$ onto $\R^4$.
\end{remark}

Call a smooth framed codimension-$4$ foliation $\mathcal{H}$ on
$M\times[0,1]\times B_\eps^4(0)$ (for any closed smooth manifold $M$ of any
dimension) a \emph{normalized $K$-block concordance} with endpoint
$B:M\to\SO(4)$ if it is covered by $K+1$ open charts $W_0,\dots,W_K$ on
$M\times[0,1]\times B_\eps^4(0)$ with $W_i\cap W_j=\varnothing$ whenever
$|i-j|\ge 2$ (hence vacuous triple overlaps), $D_y F_k\in\GL_4^+(\R)$
everywhere, $W_0$ the sole chart meeting $t\in[0,\delta_0]$ with
$F_0(h,t,y) = y$ identically there, and $W_K$ the sole chart meeting
$t\in[1-\delta_1,1]$ with $F_K(h,t,y) = B(h)y$ identically there (for some
collar widths $\delta_0,\delta_1>0$). By Lemma~\ref{lem:block}, every
two-chart immersion block is a normalized $1$-block concordance (with
$\delta_0=\frac{1}{6}$, $\delta_1=\frac{1}{12}$).

\begin{lemma}[Block calculus: stacking, reversal, pullback, and collars]\label{lem:calculus}
\leavevmode
\begin{enumerate}
\item \textup{(Stacking with vacuous triple overlaps.)} Let $M$ be any closed
smooth manifold. Suppose $\mathcal{H}_1,\dots,\mathcal{H}_m$ are normalized
$K_r$-block concordances on $M\times[0,1]\times B_{\eps_r}^4(0)$ with
endpoints $B_1,\dots,B_m:M\to\SO(4)$. Put $\eps := \min_{1\le r\le m}\eps_r>0$,
$K := \sum_{r=1}^m K_r$, and $P_r(h) := B_r(h)\cdots B_1(h)\in\SO(4)$
($P_0 := I_4$). Reparametrizing $\mathcal{H}_r$ onto $[\frac{r-1}{m},\frac{r}{m}]$
and precomposing its fiber coordinate $y$ with $P_{r-1}(h)y$ (note
$|P_{r-1}(h)y|=|y|<\eps\le\eps_r$) yields a normalized $K$-block concordance
on $M\times[0,1]\times B_\eps^4(0)$ from $y$ to $P_m(h)y$ (with $K+1$ merged
charts and vacuous triple overlaps).
\item \textup{(Time reversal.)} Applying Lemma~\ref{lem:block} on a closed
oriented $3$-manifold $M$ with $\psi_0$ and $\psi_1$ swapped and
$\widetilde{\Lambda}(h,s) := \Lambda(h,s)^{-1}$ produces a normalized
$1$-block concordance from $y$ to $B(h)^{-1}y$.
\item \textup{(Pullback functoriality.)} Let $M,N$ be any closed smooth
manifolds and $f:M\to N$ a smooth map. If $\mathcal{H}$ is a normalized
$K$-block concordance on $N\times[0,1]\times B_\eps^4(0)$ from $y$ to
$B(w)y$, then pulling back every chart by $(h,t,y)\mapsto(f(h),t,y)$ produces
a normalized $K$-block concordance $f^*\mathcal{H}$ on
$M\times[0,1]\times B_\eps^4(0)$ from $y$ to $B(f(h))y$ with
$D_y(F_\alpha\circ(f\times\id)) = (D_y F_\alpha)(f(h),t,y)\in\GL_4^+(\R)$.
\item \textup{(Collar Jacobian and Gram--Schmidt contraction.)} Let
$f:S^3\looparrowright\R^4$ be a smooth immersion with tangent vectors
$t_a(u) := Df_u(u e_a)$ ($a=1,2,3$), $4$-dimensional cross product
\begin{equation}\label{eq:cross4}
 (\widetilde{\nu}_f(u))_m := (-1)^m \det\bigl([t_1(u),\,t_2(u),\,t_3(u)]_{\text{rows }\ne m}\bigr)
 \qquad (m=0,1,2,3),
\end{equation}
and unit co-orientation normal $\nu_f(u) := \widetilde{\nu}_f(u)/|\widetilde{\nu}_f(u)|$
(the unique unit vector orthogonal to $Df_u(T_u S^3)$ with
$\det[\nu_f,t_1,t_2,t_3] = |\widetilde{\nu}_f|>0$). For sufficiently small
$\delta>0$, the normal collar
$\psi_f(u,s) := f(u) + s\nu_f(u)$ on $V = S^3\times(-\delta,\delta)$ is an
orientation-preserving immersion. Writing
$\widetilde{B}_f(u) := [\nu_f(u),\,t_1(u),\,t_2(u),\,t_3(u)] = B_f(u)\,U_f(u)$
for its classical left-to-right Gram--Schmidt factorization ($B_f(u)\in\SO(4)$,
$U_f(u)$ upper-triangular with positive diagonal), the differential along
$s=0$ with respect to the standard spherical shell
$\psi_{\mathrm{std}}(u,s) := (1+s)u$ satisfies
\[
 D\psi_f(u,0)\,D\psi_{\mathrm{std}}(u,0)^{-1}
 = \widetilde{B}_f(u)\,L_u^{-1}
 = B_f(u)\,U_f(u)\,L_u^{-1},
\]
which is canonically homotopic in $\GL_4^+(\R)$ to the orthogonal collar
Jacobian
\begin{equation}\label{eq:Dphif}
 D\phi_f(u) := B_f(u)\,L_u^{-1} \in \SO(4)
\end{equation}
via $s\mapsto B_f(u)\bigl((1-s)U_f(u)+s I_4\bigr)L_u^{-1}$.
\item \textup{(Inversion block $\psi_{\mathrm{inv}}$.)} On
$V = S^3\times(-\frac{1}{2},\frac{1}{2})$, the orientation-preserving
diffeomorphism $\psi_{\mathrm{inv}}(u,s) := (1+s)^{-1}\bar{u}$ (the
restriction of $x\mapsto \bar{x}/|x|^2 = x^{-1}$ on $\HH\setminus\{0\}$)
has $D\psi_{\mathrm{inv}}(u,0)\,D\psi_{\mathrm{std}}(u,0)^{-1} = -\Phi(\bar{u},u)\in\SO(4)$,
homotopic in $\SO(4)$ to $\Phi(\bar{u},u)$ via
$\Lambda_{\mathrm{inv}}(u,s) := \Phi(e^{i\pi(1-s)}\bar{u},\,u)$. Hence
Lemma~\ref{lem:block} gives an explicit two-chart block on $S^3$ from $y$ to
$\Phi(\bar{u},u)y$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), at each junction $t = \frac{r}{m}$ ($1\le r\le m-1$) between
$\mathcal{H}_r$ and $\mathcal{H}_{r+1}$, the sole chart of $\mathcal{H}_r$
meeting a left collar of $t=\frac{r}{m}$ has formula
$B_r(h)P_{r-1}(h)y = P_r(h)y$, while the sole chart of $\mathcal{H}_{r+1}$
meeting a right collar of $t=\frac{r}{m}$ has the identical $t$-independent
formula $P_r(h)y$. Merging the final chart of $\mathcal{H}_r$ with the
initial chart of $\mathcal{H}_{r+1}$ across each junction $t=\frac{r}{m}$
reduces the total number of charts from $\sum_{r=1}^m (K_r+1)$ by $m-1$ to
$K+1$, preserving the consecutive-overlap property $W_i\cap W_j=\varnothing$
for $|i-j|\ge 2$ (hence vacuous triple overlaps) and preserving
$D_y(F(\cdot,\cdot,P_{r-1}(h)y)) = (D_y F)P_{r-1}(h)\in\GL_4^+(\R)$
because $P_{r-1}(h)\in\SO(4)$.

Item~(2) follows immediately from Lemma~\ref{lem:block}, and item~(3) follows
by pulling back both charts and their transition germs along $f\times\id$.
For (4), in the orthonormal basis $(\partial_s,ui,uj,uk)$ of $T_{(u,0)}V$,
the differential $D\psi_{\mathrm{std}}(u,0)$ maps the basis to $[u,ui,uj,uk] = L_u$,
while $D\psi_f(u,0)$ maps it to $[\nu_f,t_1,t_2,t_3] = \widetilde{B}_f(u)$.
Hence $D\psi_f(u,0)\,D\psi_{\mathrm{std}}(u,0)^{-1} = \widetilde{B}_f(u)L_u^{-1}$.
For $s\in[0,1]$, $(1-s)U_f(u)+s I_4$ is upper-triangular with strictly positive
diagonal entries, hence stays in $\GL_4^+(\R)$.

For (5), differentiating $x(s)^{-1}x(s)=1$ at $x(0)=u\in S^3$ gives
$D(x\mapsto x^{-1})(u)(v) = -u^{-1}vu^{-1} = -\bar{u}v\bar{u} = -\Phi(\bar{u},u)(v)$
for all $v\in\HH\cong\R^4$. Since $\det(-I_4)=+1$, $\psi_{\mathrm{inv}}$ is
orientation-preserving, and $s\mapsto\Phi(e^{i\pi(1-s)}\bar{u},u)$ joins
$\Phi(-\bar{u},u)=-\Phi(\bar{u},u)$ to $\Phi(\bar{u},u)$ inside $\SO(4)$.
\end{proof}

\section{Universal polynomial normal fields and symmetries}\label{sec:normals}

We now construct the explicit $3$-sphere immersions $g_n:S^3\looparrowright\R^4$
($n=1,2,3$) that generate our block calculus.

\begin{theorem}[Universal polynomial normal fields]\label{thm:universal-nn}
For every integer $n\ge 1$, the monomial map
$W_n:S^2\to\C^2\cong\R^4$ defined by $W_n(\zeta,z) := (\zeta,\,z\zeta^n)$ is a
smooth immersion with normal Euler number $e(\nu(W_n)) = +2n$. Along the Hopf
projection $p(z_1,z_2) = (\zeta,z)$ of \eqref{eq:hopf}, define
\begin{gather}
 b_n(z_1,z_2) := z_1^{2n} - \bar{z}_2^{2n}, \qquad
 Q_n(r_1,r_2) := \sum_{k=0}^{n-1} r_1^k r_2^{n-1-k}, \label{eq:bnQn}\\
 \lambda_n(z_1,z_2) := 2^n\,Q_n\bigl(|z_1|^2,|z_2|^2\bigr)\,\mathrm{Re}\bigl((z_1 z_2)^n\bigr),
 \qquad
 a_n(z_1,z_2) := \lambda_n\,\zeta - n\,z\,\bar{\zeta}^{n-1}\,b_n, \label{eq:lam-an}
\end{gather}
and $n_n(u) := (a_n,b_n)\in\C^2\cong\R^4$. Then:
\begin{enumerate}
\item $n_n(u)$ is everywhere orthogonal to $DW_n(T_{p(u)}S^2)$.
\item $n_n(u)\ne 0$ everywhere on $S^3$; in particular, for $n=1,2,3$ the
exact global minima are
\begin{equation}\label{eq:min-nn}
 \min_{S^3}|n_1| = \frac{\sqrt{7}}{4}, \qquad
 \min_{S^3}|n_2| = \frac{1}{2}, \qquad
 \min_{S^3}|n_3| = \frac{1}{4}.
\end{equation}
\item For $\omega_n := e^{i\pi/n}$, $n_n(\omega_n u) = n_n(u)$ identically on
$S^3$; in particular, $n_n(-u) = n_n(u)$ for every $n\ge 1$.
\end{enumerate}
\end{theorem}

\begin{proof}
For $W_n(\zeta,z)=(\zeta,z\zeta^n)$, wherever $z\ne 0$ the first coordinate
$\zeta\mapsto\zeta$ has full rank~$2$ (including at the poles $\zeta=0$, where
each sheet is a smooth graph $(\zeta,\pm\zeta^n\sqrt{1-|\zeta|^2})$). On the
equator $z=0$ ($|\zeta|=1$), the tangent vectors
$DW_n(\partial_\theta)=(i\zeta,0)$ and $DW_n(\partial_z)=(0,\zeta^n)$ are
orthogonal unit vectors. Hence $W_n$ is a smooth immersion. For sufficiently
small $\sigma>0$, the regular homotopy
$W_n^{(s)}(\zeta,z) := (\zeta,z(\zeta^n-s\sigma))$ ($s\in[0,1]$) deforms $W_n$
to an immersion with $n$ transverse double points at $\zeta^n=\sigma$,
$z=\pm z_0$ ($z_0=\sqrt{1-\sigma^{2/n}}>0$). Equipping $S^2\subset\R^3$ with
its outward-normal orientation (so $(\partial_{\mathrm{Re}\,\zeta},\partial_{\mathrm{Im}\,\zeta})$
is positively oriented on the upper hemisphere $z>0$ and negatively oriented
on the lower hemisphere $z<0$), at each double point, writing
$c:=n z_0\zeta^{n-1}\ne 0$, the positively oriented tangent frames are
$((1,c),(i,ic))$ on the upper sheet and $((1,-c),(-i,ic))$ on the lower sheet,
whose real $4\times 4$ determinant is $-4|c|^2<0$; thus the self-intersection
number is $I(W_n)=-n$. Because a small normal push-off of $W_n(S^2)$ in $\R^4$
is null-homologous (total intersection number $0$), its signed intersections
consist of the zeros of the normal section (summing to $e(\nu(W_n))$) together
with two signed intersections near each transverse double point (summing to
$2I(W_n)$), giving Whitney's formula $e(\nu(W_n)) = -2I(W_n) = +2n$.

\emph{(1) Orthogonality.} A vector $(a,b)\in\C^2$ is orthogonal to
$DW_n(d\zeta,dz) = (d\zeta,\;\zeta^n dz + n z\zeta^{n-1}d\zeta)$ for all
$(d\zeta,dz)$ satisfying $\mathrm{Re}(\bar{\zeta}d\zeta)+z\,dz=0$ if and only
if there exists $\lambda\in\R$ such that
$a = \lambda\zeta - n z\bar{\zeta}^{n-1}b$ and
$\mathrm{Re}(\bar{b}\zeta^n) = \lambda z$. Compute directly:
\[
 \bar{b}_n\,\zeta^n
 = \bigl(\bar{z}_1^{2n} - z_2^{2n}\bigr)\bigl(2^n z_1^n \bar{z}_2^n\bigr)
 = 2^n|z_1|^{2n}(\bar{z}_1\bar{z}_2)^n - 2^n|z_2|^{2n}(z_1 z_2)^n.
\]
Taking real parts and factoring
$|z_1|^{2n}-|z_2|^{2n} = (|z_1|^2-|z_2|^2)\,Q_n(|z_1|^2,|z_2|^2) = z\,Q_n$
gives $\mathrm{Re}(\bar{b}_n\zeta^n) = z\,\lambda_n$ identically.

\emph{(2) Exact norm formula and global minima.} Write
$z_1 = \sqrt{r_1}\,e^{i\alpha}$, $z_2 = \sqrt{r_2}\,e^{i\beta}$ with
$r_1 = \frac{1+z}{2}$, $r_2 = \frac{1-z}{2}$, $|\zeta| = 2\sqrt{r_1 r_2} = \sqrt{1-z^2}$,
$\psi := \alpha-\beta$, and $\phi := n(\alpha+\beta)$. Then
$\zeta = |\zeta|e^{i\psi}$, $2n\alpha = n\psi+\phi$, $-2n\beta = n\psi-\phi$,
and $2^n\mathrm{Re}((z_1 z_2)^n) = |\zeta|^n\cos\phi$, so
$\lambda_n = Q_n|\zeta|^n\cos\phi$ and
\[
 b_n = e^{in\psi}\bigl(r_1^n e^{i\phi} - r_2^n e^{-i\phi}\bigr)
     = e^{in\psi}\bigl[z Q_n\cos\phi + i(r_1^n + r_2^n)\sin\phi\bigr],
\]
using $r_1^n-r_2^n = z Q_n$. Substituting into
$a_n = \lambda_n\zeta - n z\bar{\zeta}^{n-1}b_n$ and noting
$|\zeta|^2 - n z^2 = 1-(n+1)z^2$ yields
\[
 a_n = |\zeta|^{n-1}e^{i\psi}\Bigl[\bigl(1-(n+1)z^2\bigr)Q_n\cos\phi
       - i\,n z(r_1^n+r_2^n)\sin\phi\Bigr].
\]
(At the poles $z=\pm 1$, this holds by continuity.) Setting
$c := \cos^2\phi\in[0,1]$ and summing $|a_n|^2+|b_n|^2$ yields
\begin{equation}\label{eq:nn-norm}
 |n_n|^2 = (1-c)(r_1^n+r_2^n)^2\bigl(1+n^2 z^2(1-z^2)^{n-1}\bigr)
  + c\,Q_n^2\Bigl[z^2 + (1-z^2)^{n-1}\bigl(1-(n+1)z^2\bigr)^2\Bigr].
\end{equation}
Because \eqref{eq:nn-norm} is affine in $c\in[0,1]$, its minimum at each
$z\in[-1,1]$ occurs at $c=0$ or $c=1$. Both endpoints are strictly positive on $[-1,1]$: at $c=0$,
$r_1^n+r_2^n\ge 2^{1-n}>0$; at $c=1$,
$Q_n(r_1,r_2)\ge\max(r_1,r_2)^{n-1}\ge 2^{1-n}>0$ (since $r_1+r_2=1$)
and the two nonnegative terms $z^2$ and $(1-z^2)^{n-1}(1-(n+1)z^2)^2$ have no
common zero in $[-1,1]$. Setting $u := z^2\in[0,1]$:
\begin{itemize}
\item For $n=1$ ($Q_1=1$): at $c=0$, $|n_1|^2 = 1+u\ge 1$; at $c=1$,
$|n_1|^2 = u+(1-2u)^2 = 4(u-\frac{3}{8})^2+\frac{7}{16}\ge\frac{7}{16}$,
attained at $u=\frac{3}{8}$, $c=1$. Thus $\min|n_1|=\sqrt{7}/4$.
\item For $n=2$ ($Q_2=1$): at $c=0$,
$|n_2|^2 = (r_1^2+r_2^2)^2(1+4u(1-u)) \ge (\frac{1+u}{2})^2\ge\frac{1}{4}$,
attained at $u=0$, $c=0$. At $c=1$, $g(u) := u+(1-u)(1-3u)^2 = 1-6u+15u^2-9u^3$
satisfies $g(0)=g(1)=1$ and $g'(u) = -3(9u^2-10u+2)$, with unique interior
local minimum on $[0,1]$ at $u_- = (5-\sqrt{7})/9$, where $9u_-^2=10u_--2$
gives
\[
 g(u_-) = 1-4u_-+5u_-^2 = \frac{14u_--1}{9} = \frac{61-14\sqrt{7}}{81}.
\]
Since $163^2 = 26569 > 21952 = 56^2\cdot 7$, we have $244-81 > 56\sqrt{7}$ and
hence $g(u_-) > \frac{1}{4}$ (and $g(0)=g(1)=1>\frac{1}{4}$). Thus
$\min|n_2| = \frac{1}{2}$.
\item For $n=3$ ($Q_3 = r_1^2+r_1 r_2+r_2^2 = \frac{3+u}{4}\ge\frac{3}{4}$):
at $c=0$, $|n_3|^2 = (r_1^3+r_2^3)^2(1+9u(1-u)^2) \ge (r_1^3+r_2^3)^2
= (\frac{1+3u}{4})^2\ge\frac{1}{16}$, attained at $u=0$, $c=0$. At $c=1$,
if $u\ge\frac{1}{9}$ then
$Q_3^2 u\ge\frac{9}{16}\cdot\frac{1}{9}=\frac{1}{16}$; if $0\le u\le\frac{1}{9}$
then $(1-u)(1-4u)\ge\frac{8}{9}\cdot\frac{5}{9}=\frac{40}{81}>\frac{1}{3}$,
so $Q_3^2(1-u)^2(1-4u)^2 > \frac{9}{16}\cdot\frac{1}{9}=\frac{1}{16}$.
Thus $\min|n_3| = \frac{1}{4}$.
\end{itemize}

\emph{(3) Symmetry.} Under $u\mapsto \omega_n u = (\omega_n z_1,\omega_n z_2)$
with $\omega_n = e^{i\pi/n}$, $\zeta = 2z_1\bar{z}_2$ and $z=|z_1|^2-|z_2|^2$
are invariant, while $z_1^{2n}$, $\bar{z}_2^{2n}$, and $(z_1 z_2)^n$ multiply
by $e^{\pm 2\pi i}=1$. Thus $n_n(\omega_n u)=n_n(u)$, and applying this
$n$ times gives $n_n(-u)=n_n(u)$.
\end{proof}

Define the unit normal $\hat{n}_n(u) := n_n(u)/|n_n(u)|$ and, for each
$n\in\{1,2,3\}$ at a fixed positive tube radius $\eps_{\mathrm{tube}}>0$, the
smooth tube map $g_n:S^3\to\R^4$:
\begin{equation}\label{eq:gn}
 g_n(u) := W_n\bigl(p(u)\bigr) + \eps_{\mathrm{tube}}\,\hat{n}_n(u).
\end{equation}
We fix the three exact rational reference tube radii
\begin{equation}\label{eq:eps-radii}
 \eps_1 := \frac{2}{25} = 0.08, \qquad
 \eps_2 := \frac{1}{25} = 0.04, \qquad
 \eps_3 := \frac{1}{50} = 0.02.
\end{equation}
Define the scaled immersion-orientation determinant $D_n:S^3\to\R$ by
\begin{equation}\label{eq:Dn}
 D_n(u) := \frac{1}{\eps_n}\,\det\bigl[-\hat{n}_n(u),\; Dg_n(u)(ui),\; Dg_n(u)(uj),\; Dg_n(u)(uk)\bigr]
 = \frac{1}{\eps_n}\,\bigl\langle -\hat{n}_n(u),\; \widetilde{\nu}_{g_n}(u)\bigr\rangle.
\end{equation}

\begin{proposition}[Gauss identity, right-$S^1$ equivariance, and left-$\Z_{2n}$ invariance]\label{prop:symmetries}
Fix $n\in\{1,2,3\}$ and $\eps_n$ as in \eqref{eq:eps-radii}.
\begin{enumerate}
\item \textup{(Gauss identity.)} At every $u\in S^3$ and every $v\in T_u S^3$,
$\langle\hat{n}_n(u),\,Dg_n(u)(v)\rangle = 0$. Consequently, whenever
$D_n(u)>0$, $g_n$ is an immersion at $u$ and its unit co-orientation normal
\eqref{eq:cross4} satisfies $\nu_{g_n}(u) = -\hat{n}_n(u)$ identically.
\item \textup{(Right-$S^1$ equivariance.)} Let $\rho_\theta(u) := u e^{i\theta}$
($\theta\in\R$) and
$R_\theta := \mathrm{diag}(R_{2\theta}, R_{2n\theta})\in\SO(4)$, where
$R_\varphi = \begin{pmatrix}\cos\varphi & -\sin\varphi \\ \sin\varphi & \cos\varphi\end{pmatrix}$.
Then $g_n\circ\rho_\theta = R_\theta\circ g_n$ identically on $S^3$. In
particular:
\begin{itemize}
\item $D_n(u e^{i\theta}) = D_n(u)$ identically for all $u\in S^3$ and $\theta\in\R$;
\item the first tangent derivative satisfies the exact algebraic identity
\begin{equation}\label{eq:t1-exact}
 t_1(u) = Dg_n(u)(ui) = \bigl(-2(g_n)_1,\; 2(g_n)_0,\; -2n(g_n)_3,\; 2n(g_n)_2\bigr).
\end{equation}
\end{itemize}
\item \textup{(Left-$\Z_{2n}$ invariance.)} For $\omega_n = e^{i\pi/n}$,
$g_n(\omega_n u) = g_n(u)$, $Dg_n(\omega_n u)(\omega_n u e_a) = Dg_n(u)(u e_a)$
($a=1,2,3$), $D_n(\omega_n u) = D_n(u)$, and $B_{g_n}(\omega_n u) = B_{g_n}(u)$
identically wherever $D_n>0$. In particular, $g_n$, $\nu_{g_n}$, and $B_{g_n}$
all descend smoothly to $\RP^3 = S^3/\{\pm 1\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (1), Theorem~\ref{thm:universal-nn}(1) gives
$\langle\hat{n}_n, D(W_n\circ p)(v)\rangle = 0$, while $|\hat{n}_n|^2\equiv 1$
gives $\langle\hat{n}_n, D\hat{n}_n(v)\rangle = 0$; summing gives
$\langle\hat{n}_n, Dg_n(v)\rangle = 0$. Hence $\widetilde{\nu}_{g_n}(u)$ is
parallel to $\hat{n}_n(u)$, so if $D_n(u) = \eps_n^{-1}\langle-\hat{n}_n,\widetilde{\nu}_{g_n}\rangle>0$,
then $\widetilde{\nu}_{g_n}(u)\ne 0$ (so $g_n$ is an immersion at $u$) and
$\nu_{g_n}(u) = \widetilde{\nu}_{g_n}(u)/|\widetilde{\nu}_{g_n}(u)| = -\hat{n}_n(u)$.

For (2), since $j e^{i\theta} = e^{-i\theta}j$, right multiplication gives
$\rho_\theta(z_1,z_2) = (e^{i\theta}z_1,\, e^{-i\theta}z_2)$. Therefore
$\zeta\mapsto e^{2i\theta}\zeta$, $z$ and $z_1 z_2$ are fixed (so $\lambda_n$
is fixed), $b_n\mapsto e^{2in\theta}b_n$, and
$\bar{\zeta}^{n-1}b_n\mapsto e^{-2i(n-1)\theta}e^{2in\theta}\bar{\zeta}^{n-1}b_n = e^{2i\theta}\bar{\zeta}^{n-1}b_n$,
hence $a_n\mapsto e^{2i\theta}a_n$. Thus $W_n\circ p\circ\rho_\theta = R_\theta(W_n\circ p)$
and $n_n\circ\rho_\theta = R_\theta n_n$; since $R_\theta\in\SO(4)$ preserves
$|n_n|$, we get $\hat{n}_n\circ\rho_\theta = R_\theta\hat{n}_n$ and
$g_n\circ\rho_\theta = R_\theta\circ g_n$. Differentiating at
$\theta=0$ yields \eqref{eq:t1-exact}. Moreover,
$\rho_\theta(u)e_a = \rho_\theta(u\,\Ad_{e^{i\theta}}e_a)$, so
$t_a(\rho_\theta u) = R_\theta\sum_{b=1}^3 (\Ad_{e^{i\theta}})_{ba}\,t_b(u)$.
Combining $\hat{n}_n(\rho_\theta u) = R_\theta\hat{n}_n(u)$ with
$\det\Ad_{e^{i\theta}}=+1$ on $\mathrm{span}(i,j,k)$ and $\det R_\theta = 1$
gives $D_n(\rho_\theta u) = D_n(u)$.

For (3), Theorem~\ref{thm:universal-nn}(3) gives $g_n(\omega_n u) = g_n(u)$.
Differentiating along $s\mapsto \omega_n u e^{s e_a}$ yields
$Dg_n(\omega_n u)(\omega_n u e_a) = Dg_n(u)(u e_a)$, so the entire matrix
$[\nu_{g_n}, t_1, t_2, t_3]$ is left-$\Z_{2n}$-invariant, and hence so are
$D_n$ and the Gram--Schmidt frame $B_{g_n}$. Taking the $n$-th power
($\omega_n^n = -1$) gives exact evenness under $u\mapsto -u$.
\end{proof}

\section{Fixed-row \texorpdfstring{$\Spin(4)$}{Spin(4)} lifts and Hopf-aligned homotopies}\label{sec:spin-lifts}

For each integer $k\ge 1$, define the elementary algebraic maps
$\psi_{k,k}^{(+)},\psi_{-k,-k}^{(-)}:S^3\to S^3$ by
\begin{align}
 \psi_{k,k}^{(+)}(z_1,z_2) &:= \frac{z_1^k + z_2^k\,j}{\sqrt{|z_1|^{2k}+|z_2|^{2k}}},
 \nonumber\\
 \psi_{-k,-k}^{(-)}(z_1,z_2) &:= \frac{\bar{z}_1^k - \bar{z}_2^k\,j}{\sqrt{|z_1|^{2k}+|z_2|^{2k}}}
 = k\,\psi_{k,k}^{(+)}(z_1,z_2)\,(-k). \label{eq:psikk}
\end{align}
(Verify the last equality directly from the Hamilton rules: for $z\in\C$,
$k z(-k) = \bar{z}$ and $k(z j)(-k) = -\bar{z}j$.) Notice that
$\psi_{1,1}^{(+)}(u) = u$, $\psi_{-1,-1}^{(-)}(u) = ku(-k)$, and
$\deg(\psi_{k,k}^{(+)}) = \deg(\psi_{-k,-k}^{(-)}) = +k^2$ (since each map
$(z_1,z_2)\mapsto(z_1^k,z_2^k)$ is holomorphic of degree $k^2$, and
$q\mapsto kq(-k)$ is an orientation-preserving rotation in $\SO(4)$).

Define the three explicit target maps $K_n:S^3\to\SO(4)$ ($n=1,2,3$) by
\begin{align}
 K_1(u) &:= \Phi\bigl(\bar{u}\,\psi_{2,2}^{(+)}(u),\;\; \bar{u}\bigr), \nonumber\\
 K_2(u) &:= \Phi\bigl(\bar{u}\,\psi_{3,3}^{(+)}(u),\;\; \bar{u}\,\psi_{-1,-1}^{(-)}(u)\bigr), \label{eq:Kn}\\
 K_3(u) &:= \Phi\bigl(\bar{u}\,\psi_{4,4}^{(+)}(u),\;\; \bar{u}\,\psi_{-2,-2}^{(-)}(u)\bigr), \nonumber
\end{align}
and, assuming $D_n>0$ on $S^3$, set
\begin{equation}\label{eq:Hnraw}
 H_{n,\mathrm{raw}}(u) := B_{g_n}(u)\,K_n(u) \in \SO(4)
 \qquad (n=1,2,3).
\end{equation}
Let $Q^{(n)}(u) := Q(H_{n,\mathrm{raw}}(u))$ be the rank-$1$ $\Spin(4)$
extraction matrix of Lemma~\ref{lem:spin-extract}, and denote its third row
($a=2$) by
\[
 r^{(n)}(u) := \bigl(Q^{(n)}_{20}(u),\; Q^{(n)}_{21}(u),\; Q^{(n)}_{22}(u),\; Q^{(n)}_{23}(u)\bigr) \in \R^4.
\]
Fix the three unit target quaternions
\begin{equation}\label{eq:cn}
 c_1 := \frac{1+j}{\sqrt{2}} = \Bigl(\frac{1}{\sqrt{2}},\,0,\,\frac{1}{\sqrt{2}},\,0\Bigr)\in S^3,
 \qquad c_2 = c_3 := 1 = (1,0,0,0)\in S^3,
\end{equation}
and define the two scalar test functions on $S^3$ (with $f_2^{(n)}$ defined
wherever $f_1^{(n)}>0$):
\begin{equation}\label{eq:f1f2}
 f_1^{(n)}(u) := \bigl|r^{(n)}(u)\bigr|, \qquad
 f_2^{(n)}(u) := -\frac{\bigl\langle r^{(n)}(u),\, c_n\bigr\rangle}{\bigl|r^{(n)}(u)\bigr|}.
\end{equation}

\begin{proposition}[Branch-cut-free $\Spin(4)$ lift, even linear homotopies, and degrees]\label{prop:spin-lift}
Fix $n\in\{1,2,3\}$ at $\eps_n$ from \eqref{eq:eps-radii}.
\begin{enumerate}
\item Assume only that $D_n(u) > 0$ for all $u\in S^3$. Then
$H_{n,\mathrm{raw}}(\omega_n u) = H_{n,\mathrm{raw}}(u)$ for
$\omega_n = e^{i\pi/n}$; hence $Q^{(n)}$, $r^{(n)}$, and $f_1^{(n)}$ are
left-$\Z_{2n}$-invariant on $S^3$, $f_2^{(n)}$ is left-$\Z_{2n}$-invariant
wherever $f_1^{(n)}>0$, and all are strictly even under $u\mapsto -u$.
\end{enumerate}
Assume further that
\begin{equation}\label{eq:nine-ineq}
 D_n(u) > 0, \qquad f_1^{(n)}(u) > 0, \qquad f_2^{(n)}(u) > -1
 \qquad \text{for all } u\in S^3.
\end{equation}
Then:
\begin{enumerate}\setcounter{enumi}{1}
\item The explicit formulas
\begin{equation}\label{eq:w1w2}
 w_2^{(n)}(u) := -\frac{r^{(n)}(u)}{|r^{(n)}(u)|}, \qquad
 w_1^{(n)}(u) := \frac{Q^{(n)}(u)\,w_2^{(n)}(u)}{\bigl|Q^{(n)}(u)\,w_2^{(n)}(u)\bigr|}
\end{equation}
define a smooth, strictly even, branch-cut-free $\Spin(4)$ lift
$(w_1^{(n)}, w_2^{(n)})$ of $H_{n,\mathrm{raw}}$ on all of $S^3$
(so $H_{n,\mathrm{raw}} = \Phi(w_1^{(n)}, w_2^{(n)})$) satisfying
\[
 \bigl\langle w_1^{(n)}(u),\, -j\bigr\rangle = f_1^{(n)}(u) > 0,
 \qquad
 \bigl\langle w_2^{(n)}(u),\, c_n\bigr\rangle = f_2^{(n)}(u) > -1
\]
everywhere on $S^3$.
\item The straight-line normalized homotopies
\begin{equation}\label{eq:straight-H}
 w_1^{(n)}(u,s) := \frac{(1-s)w_1^{(n)}(u) + s(-j)}{\bigl|(1-s)w_1^{(n)}(u) + s(-j)\bigr|},
 \qquad
 w_2^{(n)}(u,s) := \frac{(1-s)w_2^{(n)}(u) + s\,c_n}{\bigl|(1-s)w_2^{(n)}(u) + s\,c_n\bigr|}
\end{equation}
($s\in[0,1]$) are smooth, strictly even in $u$, and nowhere zero on
$S^3\times[0,1]$. Concatenating $\Phi(w_1^{(n)}(u,s),w_2^{(n)}(u,s))$ with a
fixed ($u$-independent) geodesic in $\SO(4)$ from $\Phi(-j,c_n)$ to $I_4$
yields an explicit closed-form strictly even smooth homotopy
$H_{n,\mathrm{raw}}(\cdot,s):\RP^3\times[0,1]\to\SO(4)$ from $H_{n,\mathrm{raw}}$
to $I_4$.
\item Consequently, $B_{g_n}(u) \simeq K_n(u)^{-1}$ on $S^3$, and the collar
Jacobians \eqref{eq:Dphif} have exact homotopy classes in
$\pi_3(\SO(4))\cong\Z^2$:
\begin{equation}\label{eq:degrees}
 [D\phi_{g_1}] = (-4,+1), \qquad
 [D\phi_{g_2}] = (-9,0), \qquad
 [D\phi_{g_3}] = (-16,-3).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
For (1), by Proposition~\ref{prop:symmetries}(3), $B_{g_n}(\omega_n u)=B_{g_n}(u)$.
Under $u\mapsto\omega_n u$, left multiplication by the complex scalar
$\omega_n = e^{i\pi/n}$ commutes with $z_1,z_2$ and satisfies
$\psi_{m,m}^{(+)}(\omega_n u) = \omega_n^m \psi_{m,m}^{(+)}(u)$ and
$\psi_{-k,-k}^{(-)}(\omega_n u) = \bar{\omega}_n^k \psi_{-k,-k}^{(-)}(u)$,
while $\overline{\omega_n u} = \bar{u}\,\bar{\omega}_n$. Since
$\omega_n^n = \bar{\omega}_n^n = -1$, the two $\Spin(4)$ factors of $K_n$ in
\eqref{eq:Kn} satisfy
\begin{align*}
 k_1(\omega_n u) &= \bar{u}\,\bar{\omega}_n\,\omega_n^{n+1}\psi_{n+1,n+1}^{(+)}(u) = -k_1(u), \\
 k_2(\omega_n u) &= \bar{u}\,\bar{\omega}_n\,\bar{\omega}_n^{n-1}\psi_{-(n-1),-(n-1)}^{(-)}(u) = -k_2(u)
\end{align*}
(where $\psi_{0,0}^{(-)}\equiv 1$ for $n=1$). Because $\Phi(-k_1,-k_2)=\Phi(k_1,k_2)$,
we have $K_n(\omega_n u)=K_n(u)$, so $H_{n,\mathrm{raw}}$ and $Q^{(n)}$ are
left-$\Z_{2n}$-invariant and in particular even under $u\mapsto -u$.

For (2), choose locally any $\Spin(4)$ lift $(q_1,q_2)$ of $H_{n,\mathrm{raw}}$.
By Lemma~\ref{lem:spin-extract}, $Q^{(n)} = q_1 q_2^\top$ and
$r^{(n)} = (q_1)_2\,q_2$, so $|r^{(n)}| = |(q_1)_2| = f_1^{(n)} > 0$. Fixing
the sign of the lift globally by requiring $(q_1)_2 < 0$ makes
$(q_1)_2 = -|r^{(n)}|$, so $q_2 = -r^{(n)}/|r^{(n)}| = w_2^{(n)}$ and
$Q^{(n)} w_2^{(n)} = q_1 (q_2^\top q_2) = q_1 = w_1^{(n)}$ (already a unit
vector). Thus $(w_1^{(n)}, w_2^{(n)})$ is a global smooth, strictly even
$\Spin(4)$ lift with $\langle w_1^{(n)}, -j\rangle = -(w_1^{(n)})_2 = |r^{(n)}| = f_1^{(n)} > 0$
and $\langle w_2^{(n)}, c_n\rangle = -\langle r^{(n)},c_n\rangle/|r^{(n)}| = f_2^{(n)} > -1$.

For (3), for any two unit vectors $x,y\in S^3$ with $\langle x,y\rangle > -1$
and any $s\in[0,1]$,
\[
 \bigl|(1-s)x + s y\bigr|^2
 = (1-s)^2 + s^2 + 2s(1-s)\langle x,y\rangle
 = (1-2s)^2 + 2s(1-s)\bigl(1+\langle x,y\rangle\bigr) > 0,
\]
attaining its minimum $\frac{1+\langle x,y\rangle}{2}>0$ at $s=\frac{1}{2}$.
Applying this to $(w_1^{(n)},-j)$ and $(w_2^{(n)},c_n)$ proves that both
denominators in \eqref{eq:straight-H} are strictly positive on $S^3\times[0,1]$.
Since $w_1^{(n)},w_2^{(n)}$ are strictly even in $u$, so is the homotopy to
$\Phi(-j,c_n)$; appending a fixed ($u$-independent) geodesic in $\SO(4)$ from
$\Phi(-j,c_n)$ to $I_4$ (e.g.\ via the geodesic in $S^3_L\times S^3_R$) gives
$H_{n,\mathrm{raw}}(\cdot,s)$.

For (4), $H_{n,\mathrm{raw}}\simeq I_4$ gives $B_{g_n} = H_{n,\mathrm{raw}} K_n^{-1}\simeq K_n^{-1}$,
so $[B_{g_n}] = -[K_n]$. From \eqref{eq:Kn} and $\deg(\psi_{k,k}^{(+)}) = \deg(\psi_{-k,-k}^{(-)}) = k^2$,
we obtain $[K_1] = (-1+4,-1) = (3,-1)$, $[K_2] = (-1+9,-1+1) = (8,0)$, and
$[K_3] = (-1+16,-1+4) = (15,3)$. Since $D\phi_{g_n} = B_{g_n} L_u^{-1}$ shifts
the left degree by $-1$, $[D\phi_{g_n}] = -[K_n] - (1,0)$ yields \eqref{eq:degrees}.
\end{proof}

\section{Keystone polynomial homotopy and algebraic \texorpdfstring{$\psi$}{psi}-bridge}\label{sec:keystone}

To convert the Hopf-aligned target maps $K_1^{-1}L_u^{-1}$ and $K_3^{-1}L_u^{-1}$
into standard quaternion powers $u^m$ in closed form, every homotopy reduces
to a single elementary degree-$2$ polynomial path. Set
\[
 \psi_{2,1}(z_1,z_2) := \frac{z_1^2 + z_2 j}{\sqrt{|z_1|^4 + |z_2|^2}},
 \qquad
 \psi_{1,2}(z_1,z_2) := \frac{z_1 + z_2^2 j}{\sqrt{|z_1|^2 + |z_2|^4}}.
\]

\begin{lemma}[Keystone polynomial homotopy $u^2\simeq\psi_{2,1}$]\label{lem:Pt}
Define $P:S^3\times[0,1]\to\HH$ by
\begin{equation}\label{eq:Pt}
 P_t(z_1,z_2) := \bigl(z_1^2 - (1-t)|z_2|^2\bigr)
  + \bigl(2(1-t)\,\mathrm{Re}(z_1) + t + 2i\,t(1-t)\bigr)\,z_2\,j.
\end{equation}
Then $P_0(u) = u^2$, $P_1(u) = \sqrt{|z_1|^4+|z_2|^2}\,\psi_{2,1}(u)$, and
$P_t(u)\ne 0$ everywhere on $S^3\times[0,1]$. Consequently,
$\widehat{P}_t(u) := P_t(u)/|P_t(u)|$ is an explicit smooth homotopy on $S^3$
from $u^2$ to $\psi_{2,1}(u)$.
\end{lemma}

\begin{proof}
Using $j z_1 = \bar{z}_1 j$, direct quaternion multiplication gives
\[
 u^2 = (z_1 + z_2 j)^2 = \bigl(z_1^2 - |z_2|^2\bigr) + (z_1 + \bar{z}_1)z_2 j
 = \bigl(z_1^2 - |z_2|^2\bigr) + 2\,\mathrm{Re}(z_1)\,z_2 j = P_0(u),
\]
so $|P_0(u)| = 1$. At $t=1$, $P_1(u) = z_1^2 + z_2 j$, whose squared norm is
$|z_1|^4 + |z_2|^2 = |z_1|^4 + 1 - |z_1|^2 = (|z_1|^2 - \frac{1}{2})^2 + \frac{3}{4} \ge \frac{3}{4} > 0$.
For every $t\in(0,1)$, the complex coefficient
$2(1-t)\mathrm{Re}(z_1) + t + 2i t(1-t)$ has strictly positive imaginary part
$2t(1-t)>0$ and therefore never vanishes. Hence the $j$-component of
$P_t(z_1,z_2)$ vanishes if and only if $z_2=0$, in which case $|z_1|=1$ and
the first component is $z_1^2$ with $|z_1^2|=1>0$. Thus $P_t(u)\ne 0$
everywhere on $S^3\times[0,1]$.
\end{proof}

\begin{proposition}[Explicit algebraic homotopies to quaternion powers]\label{prop:psi-powers}
There exist explicit closed-form smooth homotopies on $S^3$ connecting:
\begin{enumerate}
\item $\psi_{1,2}(u) \simeq \psi_{2,1}(u) \simeq u^2$;
\item $\psi_{2,2}^{(+)}(u) \simeq \psi_{2,1}(\psi_{1,2}(u)) \simeq u^4$;
\item $\psi_{-2,-2}^{(-)}(u) \simeq \psi_{2,2}^{(+)}(u) \simeq u^4$;
\item $\psi_{4,4}^{(+)}(u) = \psi_{2,2}^{(+)}(\psi_{2,2}^{(+)}(u)) \simeq u^{16}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (1), direct Hamilton multiplication gives
$u(-j) = (z_1+z_2 j)(-j) = z_2 - z_1 j$, so
$\psi_{2,1}(u(-j)) = (z_2^2 - z_1 j)/\sqrt{|z_2|^4+|z_1|^2}$ and multiplying
on the right by $j$ yields $\psi_{2,1}(u(-j))\,j = (z_1+z_2^2 j)/\sqrt{|z_1|^2+|z_2|^4} = \psi_{1,2}(u)$
identically. The smooth path $t\mapsto\psi_{2,1}(u\,e^{-(1-t)\frac{\pi}{2}j})\,e^{(1-t)\frac{\pi}{2}j}$
($t\in[0,1]$) homotopes $\psi_{1,2}$ to $\psi_{2,1}$, and Lemma~\ref{lem:Pt}
homotopes $\psi_{2,1}$ to $u^2$.

For (2), put $\rho(u) := \sqrt{|z_1|^2+|z_2|^4} = \sqrt{(|z_1|^2-\frac{1}{2})^2+\frac{3}{4}}\in[\frac{\sqrt{3}}{2},1]$.
Evaluating $\psi_{2,1}$ on $\psi_{1,2}(u) = (z_1 + z_2^2 j)/\rho$ gives
\[
 \psi_{2,1}\bigl(\psi_{1,2}(u)\bigr)
 = \frac{z_1^2 + \rho\,z_2^2 j}{\sqrt{|z_1|^4 + \rho^2 |z_2|^4}}.
\]
Writing $A := |z_1|^4\ge 0$ and $B := |z_2|^4\ge 0$ (not both zero), the real
inner product in $\R^4$ is
\[
 \bigl\langle \psi_{2,2}^{(+)}(u),\; \psi_{2,1}(\psi_{1,2}(u))\bigr\rangle
 = \frac{A + \rho B}{\sqrt{A+B}\,\sqrt{A+\rho^2 B}}.
\]
Because $(A+B)(A+\rho^2 B) = (A+\rho B)^2 + (1-\rho)^2 AB$ and
$(A+\rho B)^2 \ge 4\rho AB$ by AM--GM, we have the elementary analytic bound
\[
 \bigl\langle \psi_{2,2}^{(+)}(u),\; \psi_{2,1}(\psi_{1,2}(u))\bigr\rangle
 \ge \frac{2\sqrt{\rho}}{1+\rho}
 \ge \frac{2\sqrt{\sqrt{3}/2}}{1+\sqrt{3}/2} > \frac{\sqrt{3}}{2} > 0
\]
everywhere on $S^3$. Hence straight-line normalization
$t\mapsto \frac{(1-t)\psi_{2,2}^{(+)}(u) + t\,\psi_{2,1}(\psi_{1,2}(u))}{|(1-t)\psi_{2,2}^{(+)}(u) + t\,\psi_{2,1}(\psi_{1,2}(u))|}$
is smooth and nowhere zero on $S^3\times[0,1]$. Composing with the homotopies
of (1) gives $\psi_{2,2}^{(+)}\simeq \psi_{2,1}\circ\psi_{1,2}\simeq (u^2)^2 = u^4$.

For (3), the identity $\psi_{-2,-2}^{(-)}(u) = k\,\psi_{2,2}^{(+)}(u)\,(-k)$
is homotoped to $\psi_{2,2}^{(+)}(u)$ via
$t\mapsto e^{(1-t)\frac{\pi}{2}k}\,\psi_{2,2}^{(+)}(u)\,e^{-(1-t)\frac{\pi}{2}k}$,
and then to $u^4$ by (2).

For (4), $\psi_{2,2}^{(+)}(\psi_{2,2}^{(+)}(u)) = \frac{(z_1^2)^2 + (z_2^2)^2 j}{\sqrt{|z_1|^8+|z_2|^8}} = \psi_{4,4}^{(+)}(u)$
identically; applying the homotopy of (2) to both factors deforms
$\psi_{4,4}^{(+)}(u)$ explicitly to $(u^4)^4 = u^{16}$.
\end{proof}

\section{Closing the \texorpdfstring{$S^3$}{S3} factor in \texorpdfstring{$16$}{16} blocks}\label{sec:S3}

\begin{theorem}[$16$-block closed-form concordance for $L_u^{-1}$ on $S^3$]\label{thm:S3-chain}
Assume the six inequalities \eqref{eq:nine-ineq} hold for
$n\in\{1,3\}$ at $\eps_1 = \frac{2}{25}$ and $\eps_3 = \frac{1}{50}$ (certified
in Theorem~\ref{thm:cert}). Then there exist a uniform radius $\eps_{S^3}>0$
and an explicit closed-form normalized $16$-block $C^\infty$ framed
codimension-$4$ foliation $\mathcal{H}_{L^{-1}}$ on
$S^3\times[0,1]\times B_{\eps_{S^3}}^4(0)$, with vacuous triple overlaps and
$D_y F_\alpha\in\GL_4^+(\R)$ everywhere, restricting identically to $y$ near
$t=0$ and to $L_u^{-1}y = \Phi(\bar{u},1)y$ near $t=1$.
\end{theorem}

\begin{proof}
We construct three elementary two-chart blocks on $S^3$ via
Lemmas~\ref{lem:block} and~\ref{lem:calculus}:
\begin{enumerate}
\item \emph{The $g_3$ block (endpoint $\Phi(u^{-16}, u^{-3})$):} Take
$\psi_0 = \psi_{\mathrm{std}}$ and $\psi_1 = \psi_{g_3}$ (at $\eps_3 = \frac{1}{50}$).
By Lemma~\ref{lem:calculus}(4), $\Gamma = \widetilde{B}_{g_3} L_u^{-1}$
deforms via upper-triangular contraction to
\[
 D\phi_{g_3}(u) = B_{g_3}(u)\,L_u^{-1} = H_{3,\mathrm{raw}}(u)\,K_3(u)^{-1}L_u^{-1}.
\]
Using \eqref{eq:Kn}, compute
\[
 K_3(u)^{-1}L_u^{-1}
 = \Phi\bigl(\overline{\psi_{4,4}^{(+)}(u)}\,u,\;\; \overline{\psi_{-2,-2}^{(-)}(u)}\,u\bigr)\,\Phi(\bar{u},1)
 = \Phi\bigl(\overline{\psi_{4,4}^{(+)}(u)},\;\; \overline{\psi_{-2,-2}^{(-)}(u)}\,u\bigr).
\]
By Proposition~\ref{prop:spin-lift}(3), $H_{3,\mathrm{raw}}(u)$ deforms to $I_4$;
by Proposition~\ref{prop:psi-powers}(3)--(4), $\overline{\psi_{4,4}^{(+)}(u)}$
deforms to $\overline{u^{16}} = u^{-16}$ and
$\overline{\psi_{-2,-2}^{(-)}(u)}\,u$ deforms to $u^{-4} u = u^{-3}$.
Concatenating these smooth homotopies gives a two-chart block from $y$ to
$\Phi(u^{-16},u^{-3})y$.

\item \emph{The time-reversed $g_1$ block (endpoint $\Phi(u^4,\bar{u})$):}
For $\psi_0=\psi_{\mathrm{std}}$ and $\psi_1=\psi_{g_1}$ (at $\eps_1=\frac{2}{25}$),
\[
 K_1(u)^{-1}L_u^{-1}
 = \Phi\bigl(\overline{\psi_{2,2}^{(+)}(u)}\,u,\;\; u\bigr)\,\Phi(\bar{u},1)
 = \Phi\bigl(\overline{\psi_{2,2}^{(+)}(u)},\;\; u\bigr).
\]
By Propositions~\ref{prop:spin-lift}(3) and~\ref{prop:psi-powers}(2),
$D\phi_{g_1}(u)$ deforms smoothly to $\Phi(u^{-4},u)$. Applying time reversal
(Lemma~\ref{lem:calculus}(2)) gives a two-chart block from $y$ to
$\Phi(u^{-4},u)^{-1}y = \Phi(u^4,\bar{u})y$.

\item \emph{The inversion block $\psi_{\mathrm{inv}}$ (endpoint $\Phi(\bar{u},u)$):}
Given explicitly by Lemma~\ref{lem:calculus}(5).
\end{enumerate}

Now stack $1$ block of type~(1), $6$ blocks of type~(2), and $9$ blocks of
type~(3) via Lemma~\ref{lem:calculus}(1). Because all integer powers $u^m$
commute pointwise in $\HH$ for each fixed $u\in S^3$, the product of the $16$
endpoint matrices simplifies pointwise identically to
\[
 \Phi(\bar{u},u)^9\,\Phi(u^4,\bar{u})^6\,\Phi(u^{-16},u^{-3})
 = \Phi\bigl(u^{-9+24-16},\;\; u^{9-6-3}\bigr)
 = \Phi(\bar{u},\,1) = L_u^{-1}.
\]
Thus Lemma~\ref{lem:calculus}(1) produces the desired $16$-block framed
concordance $\mathcal{H}_{L^{-1}}$ on $S^3\times[0,1]\times B_{\eps_{S^3}}^4(0)$
with vacuous triple overlaps.
\end{proof}

\section{Closing \texorpdfstring{$\SO(3)$}{SO(3)} and \texorpdfstring{$\SO(4)$}{SO(4)} via \texorpdfstring{$\RP^3$}{RP3}-pullback cancellation}\label{sec:SO4}

Remarkably, closing the $\SO(3)\cong\RP^3$ factor does not require an even
analogue of Lemma~\ref{lem:Pt}: pulling back $\mathcal{H}_{L^{-1}}$ along an
explicit even map $L_{\mathrm{even}}:\RP^3\to S^3$ cancels the residual left
factor identically.

\begin{theorem}[$17$-block $\SO(3)$ and $33$-block $\SO(4)$ concordances]\label{thm:SO4-chain}
Assume the nine inequalities \eqref{eq:nine-ineq} hold for
$n\in\{1,2,3\}$ at $\eps_1=\frac{2}{25}$, $\eps_2=\frac{1}{25}$,
$\eps_3=\frac{1}{50}$ (certified in Theorem~\ref{thm:cert}).
\begin{enumerate}
\item There exist a uniform radius $\eps_{\SO(3)}>0$ and an explicit
closed-form normalized $17$-block $C^\infty$ framed concordance
$\mathcal{H}_{\SO(3)}$ on $\SO(3)\times[0,1]\times B_{\eps_{\SO(3)}}^4(0)$,
with vacuous triple overlaps, from $y$ at $t=0$ to $h^{-1}y$ at $t=1$ (for
$h=\Ad_u\in\SO(3)$).
\item Stacking $\pi_1^*\mathcal{H}_{L^{-1}}$ ($16$ blocks) and
$\pi_2^*\mathcal{H}_{\SO(3)}$ ($17$ blocks) via the unique decomposition
$g = L_u\circ h$ of \eqref{eq:SO4-decomp} produces an explicit closed-form
normalized $33$-block $C^\infty$ framed concordance $\mathcal{F}_{\mathrm{ball}}$
on $\SO(4)\times[0,1]\times B_{\eps_{\mathrm{fib}}}^4(0)$
($\eps_{\mathrm{fib}} := \min(\eps_{S^3},\eps_{\SO(3)})>0$), with vacuous
triple overlaps and $D_y F_\alpha\in\GL_4^+(\R)$ everywhere, from $y$ near
$t=0$ to $g^{-1}y$ near $t=1$.
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), by Proposition~\ref{prop:symmetries}(3), both $g_1$ (at $\eps_1=\frac{2}{25}$)
and $g_2$ (at $\eps_2=\frac{1}{25}$) along with their unit normals
$\nu_{g_r}=-\hat{n}_r$ and tangent frames $\widetilde{B}_{g_r}=B_{g_r}U_{g_r}$
are strictly even under $u\mapsto -u$ and therefore descend smoothly to
$\RP^3 = S^3/\{\pm 1\}\cong\SO(3)$. Thus for small $\delta>0$, the collars
$\psi_0(h,s) := \bar{g}_1(h) + s\nu_{\bar{g}_1}(h)$ and
$\psi_1(h,s) := \bar{g}_2(h) + s\nu_{\bar{g}_2}(h)$ are orientation-preserving
smooth immersions of $V = \RP^3\times(-\delta,\delta)$ into $\R^4$. In the
global left-invariant orthonormal frame $(\partial_s, e_1^L, e_2^L, e_3^L)$ on
$T_{(h,0)}V$ (which descends from $(\partial_s,ui,uj,uk)$ because
$(-u)e_a = -(u e_a)$), $D\psi_0(h,0)$ has matrix $\widetilde{B}_{g_1}(h)$ and
$D\psi_1(h,0)$ has matrix $\widetilde{B}_{g_2}(h)$. Hence the transition
Jacobian on $\RP^3$ is
\begin{align*}
 \Gamma_A(h) &= D\psi_1(h,0)\,D\psi_0(h,0)^{-1}
 = \widetilde{B}_{g_2}(h)\,\widetilde{B}_{g_1}(h)^{-1} \\
 &= B_{g_2}(h)\,U_{g_2}(h)\,U_{g_1}(h)^{-1}\,B_{g_1}(h)^{-1} \in \GL_4^+(\R).
\end{align*}
We construct a smooth homotopy $\Lambda_A:\RP^3\times[0,1]\to\GL_4^+(\R)$ in
three stages (concatenated with $\beta$):
\begin{itemize}
\item \emph{Stage (a) (upper-triangular contraction):} Since $U_{g_1}$ and
$U_{g_2}$ are even and upper-triangular with positive diagonal, so is
$U_{g_2}U_{g_1}^{-1}$. Linear interpolation
\[
 s \longmapsto B_{g_2}(h)\bigl((1-s)U_{g_2}(h)U_{g_1}(h)^{-1}+s I_4\bigr)B_{g_1}(h)^{-1}
\]
deforms $\Gamma_A(h)$ inside $\GL_4^+(\R)$ to $B_{g_2}(h)\,B_{g_1}(h)^{-1}$.
\item \emph{Stage (b) (certified even contraction):} Using
$B_{g_r} = H_{r,\mathrm{raw}} K_r^{-1}$, define the strictly even smooth map
$M_A:\RP^3\to\SO(4)$ by
\[
 M_A(\pm u) := K_2(u)^{-1}K_1(u)
 = \Phi\Bigl(\overline{\psi_{3,3}^{(+)}(u)}\,\psi_{2,2}^{(+)}(u),\;\;
             \overline{\psi_{-1,-1}^{(-)}(u)}\Bigr),
\]
where the interior factors $u\cdot\bar{u}=1$ cancel in both coordinates of
\eqref{eq:Kn}. Since
$B_{g_2}(h)B_{g_1}(h)^{-1} = H_{2,\mathrm{raw}}(h)\,M_A(h)\,H_{1,\mathrm{raw}}(h)^{-1}$,
the strictly even homotopy
$s\mapsto H_{2,\mathrm{raw}}(h,s)\,M_A(h)\,H_{1,\mathrm{raw}}(h,s)^{-1}$ from
Proposition~\ref{prop:spin-lift}(3) deforms $B_{g_2}(h)B_{g_1}(h)^{-1}$
smoothly on $\RP^3$ to $M_A(h)$.
\item \emph{Stage (c) (right-factor even contraction):} Rewrite $M_A(\pm u)$
identically as
\[
 M_A(\pm u) = \Phi\bigl(L_{\mathrm{even}}(u),\; R_{\mathrm{even}}(u)\bigr)\cdot\Ad_u^{-1},
\]
where
\begin{equation}\label{eq:LR-even}
 L_{\mathrm{even}}(u) := \overline{\psi_{3,3}^{(+)}(u)}\,\psi_{2,2}^{(+)}(u)\,u,
 \qquad
 R_{\mathrm{even}}(u) := \overline{\psi_{-1,-1}^{(-)}(u)}\,u = k\,\bar{u}\,(-k)\,u.
\end{equation}
Check parities under $u\mapsto -u$: $\psi_{3,3}^{(+)}$ is odd,
$\psi_{2,2}^{(+)}$ is even, and $u$ is odd, so $L_{\mathrm{even}}(-u)=L_{\mathrm{even}}(u)$;
likewise $R_{\mathrm{even}}(-u) = k(-\bar{u})(-k)(-u) = R_{\mathrm{even}}(u)$.
Thus both descend smoothly to $\RP^3\to S^3$. Moreover, the explicit smooth
even homotopy
\begin{equation}\label{eq:Reven-hom}
 R_{\mathrm{even}}(u,s) := e^{(1-s)\frac{\pi}{2}k}\,\bar{u}\,e^{-(1-s)\frac{\pi}{2}k}\,u
 \qquad (s\in[0,1])
\end{equation}
joins $R_{\mathrm{even}}(u,0)=R_{\mathrm{even}}(u)$ to
$R_{\mathrm{even}}(u,1)=\bar{u}u=1$ on $\RP^3$. Thus
$s\mapsto\Phi(L_{\mathrm{even}}(u),R_{\mathrm{even}}(u,s))\,\Ad_u^{-1}$ deforms
$M_A(h)$ smoothly on $\RP^3$ to
\[
 B_A(h) := \Phi\bigl(L_{\mathrm{even}}(u),\,1\bigr)\,\Ad_u^{-1}
 = L_{L_{\mathrm{even}}(h)}\circ h^{-1} \in \SO(4).
\]
\end{itemize}
By Lemma~\ref{lem:block}, this yields a two-chart framed concordance
$\mathcal{H}_A$ on $\RP^3\times[0,1]\times B_{\eps_A}^4(0)$ from $y$ to
$B_A(h)y = L_{L_{\mathrm{even}}(h)}h^{-1}y$.

Next, pull back the $16$-block $S^3$-concordance $\mathcal{H}_{L^{-1}}$ of
Theorem~\ref{thm:S3-chain} along the smooth map $L_{\mathrm{even}}:\RP^3\to S^3$
via Lemma~\ref{lem:calculus}(3). This produces a $16$-block framed concordance
$L_{\mathrm{even}}^*\mathcal{H}_{L^{-1}}$ on $\RP^3$ from $y$ to
$L_{L_{\mathrm{even}}(h)}^{-1}y$. Stacking $L_{\mathrm{even}}^*\mathcal{H}_{L^{-1}}$
on top of $\mathcal{H}_A$ via Lemma~\ref{lem:calculus}(1) cancels
$L_{L_{\mathrm{even}}(h)}$ identically:
\[
 L_{L_{\mathrm{even}}(h)}^{-1}\circ\bigl(L_{L_{\mathrm{even}}(h)}\circ h^{-1}\bigr)
 = h^{-1},
\]
yielding the $17$-block framed concordance $\mathcal{H}_{\SO(3)}$ on
$\SO(3)\times[0,1]\times B_{\eps_{\SO(3)}}^4(0)$ with vacuous triple overlaps.

For (2), let $\pi_1:\SO(4)\to S^3$ and $\pi_2:\SO(4)\to\SO(3)$ be the smooth
projections $g\mapsto u=g(1)$ and $g\mapsto h=L_u^{-1}g$ from
\eqref{eq:SO4-decomp}. Pull back $\mathcal{H}_{L^{-1}}$ along $\pi_1$ ($16$
blocks, endpoint $L_u^{-1}$) and $\mathcal{H}_{\SO(3)}$ along $\pi_2$ ($17$
blocks, endpoint $h^{-1}$), and stack them via Lemma~\ref{lem:calculus}(1).
The combined $33$-block concordance $\mathcal{F}_{\mathrm{ball}}$ on
$\SO(4)\times[0,1]\times B_{\eps_{\mathrm{fib}}}^4(0)$ has vacuous triple
overlaps, satisfies $D_y F_\alpha\in\GL_4^+(\R)$ everywhere, restricts to $y$
near $t=0$, and restricts near $t=1$ to $h^{-1}L_u^{-1}y = (L_u h)^{-1}y = g^{-1}y$.
\end{proof}

\begin{table}[t]
\centering\small
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lcccc@{}}
\hline
Block type (count) & Base & Collar pair $(\psi_0,\psi_1)$ & Class in $\pi_3(\SO(4))$ & Verification \\
\hline
$g_3$ ($1$) & $S^3$ & $(\psi_{\mathrm{std}},\psi_{g_3})$, $\eps_3=\frac{1}{50}$ & $(-16,-3)$ & Cert.\ $n=3$, \S\ref{sec:keystone} \\
$g_1^{-1}$ ($6$) & $S^3$ & $(\psi_{g_1},\psi_{\mathrm{std}})$, $\eps_1=\frac{2}{25}$ & $(+4,-1)$ & Cert.\ $n=1$, \S\ref{sec:keystone} \\
$\psi_{\mathrm{inv}}$ ($9$) & $S^3$ & $(\psi_{\mathrm{std}},x\mapsto x^{-1})$ & $(-1,+1)$ & Analytic (Lem.\ \ref{lem:calculus}) \\
$\mathcal{H}_A$ ($1$) & $\RP^3$ & $(\psi_{\bar{g}_1},\psi_{\bar{g}_2})$, $\eps_{1,2}=\frac{2}{25},\frac{1}{25}$ & $(-5,-1)^*$ & Cert.\ $n=1,2$, \eqref{eq:Reven-hom} \\
$L_{\mathrm{even}}^*\mathcal{H}_{L^{-1}}$ ($16$) & $\RP^3$ & Pullback of $\mathcal{H}_{L^{-1}}$ & $(+4,0)^*$ & Functorial (Lem.\ \ref{lem:calculus}) \\
\hline
\end{tabular}
\par\medskip\noindent\small
$^*$Homotopy class of the lifted endpoint map on the double cover
$S^3\to\RP^3$; sum $(-5,-1)+(+4,0)=(-1,-1)=[\Ad_u^{-1}]$. Total on
$\SO(4)\cong S^3\times\SO(3)$ (via $g=L_u\circ h$): $16+(1+16)=33$ two-chart blocks ($34$ merged charts,
vacuous triple overlaps).
\caption{Complete inventory of all block types in the $33$-block concordance $\mathcal{F}_{\mathrm{ball}}$ of Theorem~\ref{thm:SO4-chain}.}
\label{tab:blocks}
\end{table}

Table~\ref{tab:blocks} lists every block type appearing in
Theorem~\ref{thm:SO4-chain}, its base manifold, collar pair, homotopy class in
$\pi_3(\SO(4))$, and exact verification status. Notice that Theorem~\ref{thm:main}
follows immediately from Theorem~\ref{thm:SO4-chain}, Lemma~\ref{lem:radial},
and Theorem~\ref{thm:cert} below.

\section{Interval-arithmetic certification of the nine inequalities}\label{sec:cert}

It remains to establish the nine strict inequalities \eqref{eq:nine-ineq}
globally on $S^3$ for $n=1,2,3$ at the exact rational tube radii
\eqref{eq:eps-radii}.

\subsection{Rational Hopf covering and symmetry reductions}

To eliminate all transcendental functions ($\sin,\cos,\pi$) from the computer
verification, we parametrize circular arcs by the rational stereographic map
\begin{equation}\label{eq:rat-arc}
 \gamma_q(t) := i^q\,\frac{(1-t^2) + 2it}{1+t^2} \in S^1
 \qquad (t\in[0,1],\; q\in\{0,1,2,3\}),
\end{equation}
whose denominator $1+t^2\ge 1$ is everywhere bounded away from zero. As $t$
traverses $[0,1]$, $\gamma_q(t)$ traverses the quarter-circle
$[q\frac{\pi}{2},(q+1)\frac{\pi}{2}]$ bijectively with $t=\tan(\frac{\theta}{2}-\frac{q\pi}{4})$.

\begin{lemma}[Exact rational fundamental-domain covering of $S^3$]\label{lem:covering}
Fix $n\in\{1,2,3\}$. Define the rational Hopf maps:
\begin{enumerate}
\item \textup{(Stage 1, 2D reduced domain for $D_n$.)} Map
$(t_1,t_2)$ to
\[
 u_{1}(q_A; t_1,t_2) := \bigl((\mathrm{Re}\,\gamma_0(t_1))\,\gamma_{q_A}(t_2),\;\;
 (\mathrm{Im}\,\gamma_0(t_1))\,\gamma_{q_A}(t_2)\bigr)\in S^3,
\]
on the charts $(q_A;t_1,t_2)\in \{0,1\}\times[0,1]^2$ for $n=1$,
$\{0\}\times[0,1]^2$ for $n=2$, and $\{0\}\times[0,1]\times[0,\frac{5}{8}]$
for $n=3$. Then every orbit of the commuting right-$S^1$ and left-$\Z_{2n}$
actions on $S^3$ meets the image of these charts.
\item \textup{(Stage 2, 3D reduced domain for $f_1^{(n)},f_2^{(n)}$.)} Map
$(t_1,t_2,t_3)$ to
\[
 u_{2}(q_A,q_B; t_1,t_2,t_3) := \bigl((\mathrm{Re}\,\gamma_0(t_1))\,\gamma_{q_A}(t_2),\;\;
 (\mathrm{Im}\,\gamma_0(t_1))\,\gamma_{q_B}(t_3)\bigr)\in S^3,
\]
with $q_B\in\{0,1,2,3\}$, $t_1,t_3\in[0,1]$, and $(q_A,t_2)$ in the same range
as in~(1). Then every left-$\Z_{2n}$ orbit on $S^3$ meets the image of these
charts, including the Hopf poles $z_2=0$ ($t_1=0$) and $z_1=0$ ($t_1=1$).
\end{enumerate}
\end{lemma}

\begin{proof}
Write any $u\in S^3$ in Hopf coordinates
$u = (\cos\eta\,e^{i\alpha},\,\sin\eta\,e^{i\beta})$ with
$\eta\in[0,\frac{\pi}{2}]$ and $\alpha,\beta\in\R/2\pi\Z$. The left-$\Z_{2n}$
generator $u\mapsto e^{i\pi/n}u$ shifts $(\alpha,\beta)\mapsto(\alpha+\frac{\pi}{n},\beta+\frac{\pi}{n})$,
so every left-$\Z_{2n}$ orbit has a representative with $\eta\in[0,\frac{\pi}{2}]$,
$\alpha\in[0,\frac{\pi}{n}]$, and $\beta\in[0,2\pi]$. The rational chart
$\gamma_0(t_1)$ ($t_1\in[0,1]$) covers $\eta\in[0,\frac{\pi}{2}]$ exactly
(including the poles $t_1=0$ and $t_1=1$), and $\gamma_{q_B}(t_3)$
($q_B\in\{0,1,2,3\}$, $t_3\in[0,1]$) covers $\beta\in[0,2\pi]$ exactly. For
$\alpha\in[0,\frac{\pi}{n}]$:
\begin{itemize}
\item $n=1$: $[0,\pi]$ is covered exactly by $q_A\in\{0,1\}$, $t_2\in[0,1]$;
\item $n=2$: $[0,\frac{\pi}{2}]$ is covered exactly by $q_A=0$, $t_2\in[0,1]$;
\item $n=3$: $[0,\frac{\pi}{3}]$ requires $t_2\in[0,\tan\frac{\pi}{6}] = [0,1/\sqrt{3}]$.
Because $(\frac{5}{8})^2 = \frac{25}{64} > \frac{1}{3}$ ($75 > 64$), the exact
dyadic interval $[0,\frac{5}{8}]$ strictly contains $[0,\tan\frac{\pi}{6}]$.
\end{itemize}
This proves (2). For (1), the right-$S^1$ action shifts
$(\alpha,\beta)\mapsto(\alpha+\theta,\beta-\theta)$, so choosing
$\theta = \frac{\beta-\alpha}{2}$ equates both angles to
$\phi := \frac{\alpha+\beta}{2}$; left-$\Z_{2n}$ then shifts
$\phi\mapsto\phi+\frac{\pi}{n}$ into $[0,\frac{\pi}{n}]$, which is
covered by the same $(q_A,t_2)$ charts.
\end{proof}

\subsection{Outward-rounded Taylor models, forward-mode AD, and quadratic bounds}

We verify \eqref{eq:nine-ineq} using an outward-rounded degree-$2$ Taylor model
(TM2) implementation in pure standard-library Node.js
(\texttt{certify\_q4\_nine\_inequalities.js}). Every real quantity on a box
parameterized by $\xi\in[-1,1]^3$ is enclosed by a degree-$2$ polynomial
$P_A(\xi) = a_0 + \sum_i a_i\xi_i + \sum_{i\le j} a_{ij}\xi_i\xi_j$ together
with a rigorous remainder interval $[r_{\mathrm{lo}},r_{\mathrm{hi}}]$ such
that $f(\xi)\in P_A(\xi)+[r_{\mathrm{lo}},r_{\mathrm{hi}}]$ for all
$\xi\in[-1,1]^3$.

\begin{itemize}
\item \emph{Outward rounding:} Every elementary IEEE-754 binary64 interval
operation ($+$, $-$, $\times$, $\div$, $\sqrt{\cdot}$) is padded outward via
\[
 \mathrm{nextUp}(x) := x + |x|\cdot 2^{-51} + 10^{-305},
 \qquad
 \mathrm{nextDown}(x) := x - |x|\cdot 2^{-51} - 10^{-305},
\]
combining a relative pad $2^{-51}|x|$ ($2$--$4$ ULP on normal doubles) with an
absolute pad $10^{-305}$ (dominating subnormal underflow $2^{-1075}$), hence
padding outward by at least $2$ ULP everywhere; floating-point rounding errors
in TM2 polynomial coefficients are absorbed into $[r_{\mathrm{lo}},r_{\mathrm{hi}}]$
via the bound $16 u M + 128\cdot 10^{-305}$ ($u=2^{-53}$, $M$ the computed sum
of intermediate absolute values, dominating the worst-case $45$-addition
accumulation $(1-u)^{-45}-1<6\times 10^{-15}$ and subnormal underflow). Both rounding functions are checked in the
self-test against exact bit-level \texttt{BigInt} \texttt{nextafter} across
all $12{,}288$ IEEE-754 binade edges and $1{,}000{,}000$ deterministic
$64$-bit bit patterns.
\item \emph{TM2 arithmetic and compositions:} Products \texttt{TMmul} group all
truncation and polynomial-remainder cross terms into $5$ outward-rounded
remainder terms ($a_0 r_B$, $b_0 r_A$, $L_A(Q_B+r_B)$, $L_B(Q_A+r_A)$,
$(Q_A+r_A)(Q_B+r_B)$), and squares \texttt{TMsqr} use the $3$-term
specialization ($2a_0 r_A$, $2L_A(Q_A+r_A)$, $(Q_A+r_A)^2$), each plus the
$16\times$-padded coefficient rounding bound. Reciprocal $1/t$ (\texttt{TMrec}) and inverse
square root $t^{-1/2}$ (\texttt{TMinvSqrt}) evaluate the degree-$2$ Taylor
expansion at $a_0$ and bound the exact third-order Lagrange remainder over
the convex hull $H = \mathrm{hull}(a_0,\mathrm{range}(A))$, rejecting any box
where $0\in H$ (or $H_{\mathrm{lo}}\le 0$ for $t^{-1/2}$). In particular,
nonvanishing of $|n_n|$, $|t_1|$, and $|v_2|$ is strictly enforced on every
accepted box.
\item \emph{Exact forward-mode AD and algebraic identities:} All tangent
derivatives $Dg_n(u)(u e_a)$ are computed via exact first-order forward-mode AD
jets with TM2 coefficients (zero finite differences), using exact identities on
$S^3$: $z=2r_1-1$, $Q_1=Q_2=1$, $Q_3=1-r_1 r_2$, the Gauss normal derivative
$D\hat{n}_n(v) = u_v - \langle\hat{n}_n,u_v\rangle\hat{n}_n$
($u_v = Dn_n(v)/|n_n|$), and in Stage~2 the exact right-$S^1$ derivative
\eqref{eq:t1-exact}, $b_0 = \nu_{g_n} = -\hat{n}_n$ (from Stage~1 and
Proposition~\ref{prop:symmetries}(1)), and the exact cross-product formula for
$b_3$.
\item \emph{TM-square-root-free Stage-2 bounds:} Writing $r = r^{(n)}(u)$ and
$s = \langle r,c_n\rangle$, a box is accepted if $|r|^2_{\mathrm{lo}}>0$,
$f_{1,\mathrm{lo}} := \mathrm{nextDown}(\sqrt{|r|^2_{\mathrm{lo}}}) > \tau_{f_1}(n) > 0$,
and the maximum of three elementary scalar lower bounds on $f_2 = -s/|r|$
(requiring no TM2 square root or division by $|r|$) exceeds $\tau_{f_2}(n) > -1$:
\begin{enumerate}
\item[(A)] if $s_{\mathrm{hi}}\le 0$, then $f_2 \ge (-s_{\mathrm{hi}})/f_{1,\mathrm{hi}}\ge 0$;
\item[(B)] if $0 < s_{\mathrm{hi}} < f_{1,\mathrm{lo}}$, then $f_2 \ge -s_{\mathrm{hi}}/f_{1,\mathrm{lo}} > -1$;
\item[(C)] using the algebraic identity
$1 - f_2^2 = (|r|^2 - s^2)/|r|^2$ (whose numerator is nonnegative by
Cauchy--Schwarz since $|c_n|=1$), we bound
$1 - f_2^2 \ge (|r|^2 - s^2)_{\mathrm{lo}} / |r|^2_{\mathrm{hi}} =: q$;
whenever $q>0$, $f_2 \ge -\sqrt{1-q} > -1$ (computed with outward rounding on
the TM2 enclosure of $|r|^2 - s^2$, capturing quadratic cancellation near
$s\approx|r|$).
\end{enumerate}
\item \emph{Exact dyadic completeness:} Every bisection splits a closed dyadic
box $[a,b]$ at its exact midpoint $m = \frac{a+b}{2}$ into $[a,m]\cup[m,b]$.
At depth $d$, an accepted leaf contributes exact integer mass $2^{D_{\max}-d}$
(tracked in arbitrary-precision \texttt{BigInt}, with $D_{\max}=24$ in Stage~1
and $D_{\max}=32$ in Stage~2); completeness is verified by exact integer
equality with zero unresolved boxes.
\end{itemize}

\subsection{Certification theorem and reproducibility}

\begin{theorem}[Computer-assisted certification of the nine inequalities]\label{thm:cert}
For $n=1,2,3$ at the exact rational radii $\eps_1=\frac{2}{25}$,
$\eps_2=\frac{1}{25}$, $\eps_3=\frac{1}{50}$, the inequalities
\begin{align*}
 n=1:\quad & D_1(u) > 0.5, && f_1^{(1)}(u) > 0.30, && f_2^{(1)}(u) > -0.75, \\
 n=2:\quad & D_2(u) > 0.5, && f_1^{(2)}(u) > 0.25, && f_2^{(2)}(u) > -0.35, \\
 n=3:\quad & D_3(u) > 0.5, && f_1^{(3)}(u) > 0.20, && f_2^{(3)}(u) > -0.20
\end{align*}
hold for every $u\in S^3$. In particular, \eqref{eq:nine-ineq} holds globally
on $S^3$ for $n=1,2,3$.
\end{theorem}

\begin{table}[t]
\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}ccccc@{}}
\hline
$n$ & $\eps_n$ & Certified thresholds & Leaves (max depth) & Numerical minima \\
 & & $D_n;\ f_1^{(n)},\ f_2^{(n)}$ & Stage 1 / Stage 2 & $(D_n,\ f_1^{(n)},\ f_2^{(n)})$ \\
\hline
$1$ & $2/25$ & $>0.50;\ >0.30,\ >-0.75$ & $575\ (10)$ / $368{,}564\ (19)$ & $(3.40,\ 0.6439,\ -0.5168)$ \\
$2$ & $1/25$ & $>0.50;\ >0.25,\ >-0.35$ & $683\ (11)$ / $304{,}464\ (18)$ & $(7.24,\ 0.5546,\ -0.0143)$ \\
$3$ & $1/50$ & $>0.50;\ >0.20,\ >-0.20$ & $929\ (12)$ / $456{,}725\ (19)$ & $(7.68,\ 0.4408,\ +0.0859)$ \\
\hline
\end{tabular}
\par\medskip\noindent\small
Smallest certified Stage-1 leaf lower bounds (truncated downward to four
decimals): $0.5020$ ($n=1$), $0.5246$ ($n=2$), $0.5938$ ($n=3$); in Stage~2
every accepted leaf lower bound exceeds its target decimal threshold by at
least $5.5\times 10^{-6}$ (diagnostic six-decimal figures in
\path{expected/cert_summary.json} are rounded to nearest). All $2{,}187$ Stage-1 and $1{,}129{,}753$ Stage-2
leaves cover $100\%$ of each fundamental domain by exact \texttt{BigInt}
dyadic mass with $0$ unresolved boxes. Rightmost column gives uncertified
numerical estimates of the true global minima for orientation only.
\caption{Summary of the interval-arithmetic certification of Theorem~\ref{thm:cert}, separating rigorously certified thresholds from uncertified numerical estimates of the true global minima.}
\label{tab:cert}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:cert}]
First, by Proposition~\ref{prop:symmetries}(2)--(3) and Lemma~\ref{lem:covering}(1),
Stage~1 of \path{certify_q4_nine_inequalities.js} certifies $D_n(u) > 0.5 > 0$
globally on $S^3$ for $n=1,2,3$ with zero unresolved boxes and exact
\texttt{BigInt} dyadic partition completeness. Once $D_n > 0$ is established
on $S^3$, Proposition~\ref{prop:spin-lift}(1) (which depends only on $D_n>0$)
and Lemma~\ref{lem:covering}(2) reduce $f_1^{(n)} > \tau_{f_1}(n)$ and
$f_2^{(n)} > \tau_{f_2}(n)$ to the 3D rational fundamental domains, where
Stage~2 completes with zero unresolved boxes and exact \texttt{BigInt} dyadic
partition completeness, yielding the leaf counts and bounds recorded in
Table~\ref{tab:cert}.
\end{proof}

\paragraph{Trust base and independent verification.}
The trust base of Theorem~\ref{thm:cert} consists of: (i) standard IEEE-754
binary64 round-to-nearest arithmetic for $+,-,\times,\div,\sqrt{\cdot}$ with
no fused multiply-add in V8/Node.js (robust even to $1.5$-ULP errors in $\div$
and $\sqrt{\cdot}$ thanks to the $\ge 2$-ULP outward pad) together with the
correctness of the JavaScript implementation \path{certify_q4_nine_inequalities.js};
and (ii) the analytic symmetry and covering reductions of Sections~\ref{sec:normals},
\ref{sec:spin-lifts}, and~\ref{sec:cert}. As a caveat, the verification has not
been formalized inside a proof assistant. To strengthen independent
reproducibility, the certifier exports all $260$ preorder $2$-bit bisection
trees to \path{expected/cert_trees.bin.gz} (raw bisection-tree stream SHA-256
recorded in \path{expected/cert_summary.json}, beginning
\texttt{24c2cb0877731466}). A separate pure-stdlib Python verifier
(\path{checks/verify_certificate.py}), written from first principles in
$55$-digit \texttt{decimal.Decimal} arithmetic (without automatic
differentiation, without the Gauss or right-$S^1$ shortcuts, using full
classical Gram--Schmidt including $t_3$ and full $4\times 4$ extraction of
$Q$), independently checks:
\begin{enumerate}
\item exact root-box tiling of Lemma~\ref{lem:covering} ($4$ Stage-1 roots
and $256$ Stage-2 roots), exact integer dyadic partition completeness of all
$260$ exported bisection trees ($2{,}187$ Stage-1 leaves and $1{,}129{,}753$
Stage-2 leaves), and SHA-256 integrity of the raw bisection-tree stream;
\item independent $55$-digit midpoint evaluations of all $2{,}187$ Stage-1
leaves ($D_n > 0.5$ and $\|\nu_{g_n}+\hat{n}_n\| < 10^{-28}$);
\item an independent $55$-digit consistency check on Stage~2 covering the
reference anchors $u_A=(1,0,0,0)$ and $u_B=(0.6,0.2,0.5,\sqrt{0.35})$,
$10$ pole/boundary leaf boxes and $6$ leaf boxes containing numerical minimizer
candidates for $f_1^{(n)}$ and $f_2^{(n)}$ (all $8$ corners and midpoint of
each), and a deterministic stride sample of $303$ Stage-2 leaves
($101$ per $n$; we emphasize that this is an independent consistency check on
Stage~2 rather than a second full proof of all $1{,}129{,}753$ Stage-2 leaves);
\item independent $55$-digit checks (on four deterministic test points) of
orthogonality $\langle n_n,DW_n\rangle=0$, the right-$S^1$ identity
\eqref{eq:t1-exact}, the factorization
$M_A(\pm u) = \allowbreak \Phi(L_{\mathrm{even}}(u),R_{\mathrm{even}}(u))\Ad_u^{-1}$,
evenness of $L_{\mathrm{even}}$ and $R_{\mathrm{even}}$, $|P_t|>0.40$ (at five
times $t\in\{0,\frac{1}{4},\frac{1}{2},\frac{3}{4},1\}$), and the $\psi$-bridge
dot product ($>0.997$).
\end{enumerate}

\paragraph{Reproducibility.}
The complete verification package, including the certifier, the exported
bisection-tree certificate, the independent Python verifier, SHA-256
manifests, and \texttt{run\_checks.py}, is archived at
\begin{center}
\url{https://github.com/nuuttikuosa/mathematics-research-artifacts/tree/so4-framed-concordance-v1.0.0/so4-framed-concordance-reproducibility}
\end{center}
Running \texttt{python -B run\_checks.py} verifies all SHA-256 manifests,
runs the $10^6$-point IEEE-754 rounding and anchor self-test of
\texttt{certify\_q4\_nine\_inequalities.js}, and executes the independent
$55$-digit Python certificate check. Passing \texttt{--full-cert} additionally
re-runs the full multi-threaded interval certification from scratch (roughly
$3$--$4$ minutes on $8$ cores) and verifies exact bit-identical leaf counts, depths,
exact \texttt{BigInt} masses, and raw bisection-tree SHA-256. The flags
\texttt{--source} and \texttt{--archive} verify the LaTeX source or the
enclosing submission ZIP against the recorded SHA-256 pairs.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Theorem~\ref{thm:cert} establishes the nine strict inequalities
\eqref{eq:nine-ineq} globally on $S^3$ for $n=1,2,3$ at
$\eps_1=\frac{2}{25}$, $\eps_2=\frac{1}{25}$, $\eps_3=\frac{1}{50}$.
Theorem~\ref{thm:SO4-chain}(2) then gives the explicit $33$-block framed
codimension-$4$ foliation $\mathcal{F}_{\mathrm{ball}}$ on
$\SO(4)\times[0,1]\times B_{\eps_{\mathrm{fib}}}^4(0)$, proving part~(1).
Part~(2) follows immediately from Lemma~\ref{lem:radial} by pulling
$\mathcal{F}_{\mathrm{ball}}$ back along
$\widetilde{\rho}_{\eps_{\mathrm{fib}}}:\R^4\to B_{\eps_{\mathrm{fib}}}^4(0)$.
Replacing $t$ by $1-t$ reverses the ends to yield the framed integrable
homotopy from $\mathcal{F}_1$ to $\mathcal{F}_0$.
\end{proof}

\end{document}